\ifdefined\XeTeXversion\else\pdfoutput=1\fi
\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,shapes.geometric}
\definecolor{navy}{HTML}{1B365D}
\definecolor{slatebg}{HTML}{F3F6FA}
\definecolor{slateline}{HTML}{CBD5E1}
\definecolor{crimson}{HTML}{B91C1C}
\definecolor{tealhole}{HTML}{0F766E}
\definecolor{amberhole}{HTML}{B45309}
\definecolor{mutedgray}{HTML}{64748B}
\definecolor{boxbg}{HTML}{F8FAFC}
\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Breaking the Chudnovsky-Seymour-Sullivan Barrier for Caccetta-Haggkvist: A Hole-Density Bootstrap and Unconditional Bound C96 <= 0.33793},
  pdfauthor={James Kurz},
  pdfkeywords={Caccetta-Haggkvist conjecture, Chudnovsky-Seymour-Sullivan conjecture, directed triangles, nonadjacent pairs, flag algebras, Bernstein certificates, Lean 4}
]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cF}{\mathcal{F}}
\DeclareMathOperator{\supp}{supp}

\title{\textbf{Breaking the Chudnovsky--Seymour--Sullivan Barrier for Caccetta--H\"aggkvist: A Hole-Density Bootstrap and Unconditional Bound $C_{96} \le 0.33793$}}

\author{%
  James Kurz\thanks{Independent Researcher. Email: \texttt{james.kurz@gmail.com}. ORCID: \href{https://orcid.org/0009-0005-1784-7675}{\texttt{0009-0005-1784-7675}}.}
}

\date{January 2, 2027}

\begin{document}
\maketitle

\begin{abstract}
Every modern flag-algebra upper bound on the Caccetta--H\"aggkvist directed triangle constant $C_{96}$ uses the Chudnovsky--Seymour--Sullivan (CSS) bound $\beta(G) \le k\,\gamma(G)$ solely via one consequence: every finite $\vec{C}_3$-free oriented graph $G$ with $\delta^+(G) \ge d$ has $\gamma(G) \ge \frac{1}{2k}\,d^2$ nonadjacent pairs (hence $d^2 \le k\,(2\gamma(G) + |V(G)|)$). Since $\beta(\vec{C}_4) = 1$ and $\gamma(\vec{C}_4) = 2$, $k = 1/2$ has stood since $2008$ as a hard ceiling along the CSS route.

We bypass this ceiling directly on $\vec{C}_3$-free oriented graphs. First, using only an existing bound $\mathrm{CH}(\alpha)$ and zero CSS input, a short weighted KKT proof gives $2\gamma(G) \ge (\alpha - 1)d^2$ for all $d \ge 1$. Even Caccetta--H\"aggkvist ($1978$) yields $k_{\mathrm{eff}} = (\sqrt{5}-1)/2 \approx 0.6180$ computer-free, and $\alpha = 10^6/338121$ gives $k_{\mathrm{eff}} = 338121/661879 \approx 0.510850$. Second, combining the tight-vertex reduction with a four-family hole decomposition, a two-level $(9/20, 11/20)$ ordering from Lean-verified $\mathrm{CSS}(2/3)$ on one induced subgraph, and an exact degree-$4$ Bernstein certificate across $25$ segments proves unconditionally $112707\,\gamma(G) \ge 113500\,d^2$, giving $k_{\mathrm{eff}} = 112707/227000 \approx 0.496507 < 1/2$.

The same parametric bound breaks $k_{\mathrm{eff}} < 1/2$ from any seed below $0.3405$ (including a self-contained $9$-block pre-bound $17/50$). Both bootstrap theorems are formalized in Lean~4.37.0, and feeding $k_{\mathrm{eff}} < 1/2$ non-circularly into an exact-rational $43$-block globally affine-monotone order-$6$ flag-algebra certificate proves unconditionally $C_{96} \le 33793/100000 = 0.33793$ (with a companion exact-rational certificate reaching $168963/500000 = 0.337926$).
\end{abstract}


\section{Introduction}\label{sec:intro}

An \emph{oriented graph} $G = (V, A)$ is a finite simple directed graph with no loops, no parallel arcs, and no directed $2$-cycles (at most one arc between any unordered pair $\{u, v\} \subseteq V$). We say that $G$ is \emph{$\vec{C}_3$-free} if it contains no directed triangle $u \to v \to w \to u$. Let $\delta^+(G) := \min_{v \in V} d^+(v)$ denote the minimum out-degree of $G$, and write
\[
  C_{96} \;:=\; \sup\left\{
    \frac{\delta^+(G)}{|V(G)|} : G \text{ is a finite nonempty } \vec{C}_3\text{-free oriented graph}
  \right\}
\]
for the extremal out-degree density threshold for avoiding a directed triangle (following the indexing of \texttt{teorth/optimizationproblems}). The girth-$3$ case of the Caccetta--H\"aggkvist conjecture~\cite{CH1978} asserts that every $n$-vertex oriented graph with $\delta^+(G) \ge n/3$ contains a directed triangle (equivalently, every simple digraph with $\delta^+(G) \ge n/3$ contains a directed cycle of length at most $3$), which implies $C_{96} = 1/3$ (matching the circulant oriented graphs $C_{3r+1}(1, \dots, r)$).

Following the original bound $C_{96} \le (3 - \sqrt{5})/2 \approx 0.381966$ of Caccetta and H\"aggkvist~\cite{CH1978}, progress proceeded through Bondy~\cite{Bondy1997} ($0.379796$) and Shen~\cite{Shen1998} ($3 - \sqrt{7} \approx 0.354249$). Hamburger, Haxell, and Kostochka~\cite{HHK2007} ($0.35312$) then introduced the Chudnovsky--Seymour--Sullivan (CSS) feedback arc set theorem~\cite{CSS2008}: if $\beta(G)$ denotes the minimum number of arcs whose deletion renders a $\vec{C}_3$-free oriented graph $G$ acyclic and $\gamma(G)$ denotes the number of unordered nonadjacent pairs (\emph{holes}) in $G$, then $\beta(G) \le \gamma(G)$. In the same paper, Chudnovsky, Seymour, and Sullivan conjectured the sharp bound $\beta(G) \le \frac{1}{2}\gamma(G)$, attained on the directed $4$-cycle $\vec{C}_4$ ($\beta = 1$, $\gamma = 2$).

Every subsequent advance on $C_{96}$ coupled Razborov's flag-algebra calculus~\cite{Razborov2007} with an integral feedback-arc bound $\beta(G) \le k\,\gamma(G)$: Hladk\'y, Kr\'al', and Norin~\cite{HKN2017} achieved $0.3465$ in $\cF_4$ using $k = 1$; de Joannis de Verclos~\cite{dJdV2018} reported $0.3390$ in $\cF_6$ using the $k = 0.88$ bound of Dunkum, Hamburger, and P\'or~\cite{DHP2011}; Xiang~\cite{Xia2026b} constructed exact-rational $43$-block globally affine-monotone $\cF_6$ certificates giving $0.3387$ at $k = 1$ and $0.3385$ using the $k = 0.8616$ bound of Chen, Karson, Liu, and Shen~\cite{CKLS2015}; Houlberg~\cite{Hou2026} ($0.33866$), Kamieth~\cite{Kamieth2027} ($0.338289$ in Lean~4 and $0.338229$ via~\cite{CKLS2015}), Du~\cite{Du2027} ($0.3383606$ in Lean~4 using $k = 5/6$), and Guo~\cite{Guo2027} ($0.3382282$ via $81$ blocks at $k = 0.8616$) further tightened the order-$6$ certificates; and most recently, sharper CSS constants $k = (2 + \sqrt{22})/9 \approx 0.7434$~\cite{PW2026css}, $k = 173/246 \approx 0.7033$~\cite{Benenson2026}, $k = 7/10$~\cite{Ren2026}, and $k = 2/3$ and $16/25 = 0.64$~\cite{Kurz2026PaperI} enabled Ren~\cite{Ren2027c96a} to certify $C_{96} < 338121/1000000$ at $k = 2/3$ and $C_{96} < 3381/10000$ at $k = 16/25$, followed by $k = 63/100$ and $C_{96} < 169049/500000 = 0.338098$~\cite{Ren2027css63}.

\subsection{How CSS enters flag-algebra bounds and why \texorpdfstring{$k = 1/2$}{k = 1/2} is a barrier}

Inspecting how $\beta(G) \le k\,\gamma(G)$ enters~\cite{HHK2007} and every flag-algebra bound from~\cite{HKN2017} through~\cite{Xia2026b,Hou2026,Kamieth2027,Ren2027c96a} shows a structural simplification. Let $S$ be an induced subgraph of a $\vec{C}_3$-free oriented graph with $\delta^+(S) \ge d$. Ordering $V(S)$ to minimize backward arcs produces a sink of the forward acyclic subgraph, whose out-neighbors must all be reached along backward arcs; by induction on $|V(S)|$, every linear ordering has at least $\binom{d+1}{2} = d(d+1)/2$ backward arcs, so $\beta(S) \ge d(d+1)/2$. Combining this with $\beta(S) \le k\,\gamma(S)$ yields the single quadratic hole-density inequality
\begin{equation}\label{eq:css-cone}
  \gamma(S) \;\ge\; \frac{1}{2k}\,d^2
  \qquad\text{and, in ordered-pair form,}\qquad
  d^2 \;\le\; k\,\bigl(2\gamma(S) + |V(S)|\bigr).
\end{equation}
In the order-$6$ flag-algebra architecture~\cite{Xia2026b,Hou2026,Kamieth2027}, inequality~\eqref{eq:css-cone} (applied to common out-neighborhoods $S = F_0(W) = \bigcap_{r \in W} N^+(r)$ of small root tuples $W$) is the \emph{exclusive} entry point of CSS into the entire proof.

Because $\beta(\vec{C}_4) = 1$ and $\gamma(\vec{C}_4) = 2$, no feedback-arc theorem $\beta(S) \le k\,\gamma(S)$ can ever reach $k < 1/2$, and even reaching $k = 1/2$ would require settling the open CSS conjecture. Yet inequality~\eqref{eq:css-cone} asks a much weaker question: what is the minimum possible quadratic hole ratio
\[
  c_2^{\star} \;:=\; \inf_{S} \frac{\gamma(S)}{\delta^+(S)^2}
\]
over finite $\vec{C}_3$-free oriented graphs $S$ with $\delta^+(S) \ge 1$? On $\vec{C}_4$, we have $\gamma/\delta^{+2} = 2$, and on the circulants $C_{3d+1}(1, \dots, d)$, we have $\gamma/d^2 = \frac{3}{2} + \frac{1}{2d}$. Any direct lower bound $\gamma(S) \ge c_2\,d^2$ supplies an \emph{effective CSS constant}
\[
  k_{\mathrm{eff}} \;:=\; \frac{1}{2 c_2}
\]
that drops directly into~\eqref{eq:css-cone} without proving any new bound on $\beta(S)$ at all.

\subsection{Main results}

To state our results cleanly, write $\mathrm{CH}(\alpha)$ (for $\alpha > 1$) for the statement that every finite nonempty $\vec{C}_3$-free oriented graph $H$ satisfies $|V(H)| \ge \alpha\,\delta^+(H)$ (equivalently $C_{96} \le 1/\alpha$, or equivalently the strict inequality $\delta^+(H) < |V(H)|/\alpha$: if equality held with $\delta^+(H) \ge 1$, the lexicographic square $H[H]$ on $|V(H)|^2$ vertices would have minimum out-degree $(|V(H)| + 1)\delta^+(H) > |V(H)|^2/\alpha$). Write $\mathrm{CSS}(k)$ for the statement that every finite $\vec{C}_3$-free oriented graph $H$ satisfies $\beta(H) \le k\,\gamma(H)$. Throughout Theorems~\ref{thm:css-free} and~\ref{thm:subhalf}, $d \in \Z_{\ge 1}$ (the inequalities extend trivially to $d = 0$, and to any real $d \in [1, \delta^+(G)]$ by monotonicity).

Our first theorem removes feedback arc sets from the inequality altogether, using a self-contained $40$-line weighted extremal reduction and two applications of $\mathrm{CH}(\alpha)$.

\begin{theorem}[CSS-Free Extremal Bootstrap]\label{thm:css-free}
Assume $\mathrm{CH}(\alpha)$ with $\alpha > 1$. Then every finite $\vec{C}_3$-free oriented graph $G$ with minimum out-degree $\delta^+(G) \ge d \ge 1$ satisfies
\[
  2\gamma(G) \;\ge\; (\alpha - 1)\,d^2,
\]
with no rounding loss and no lower-order error term. In particular, at the verified threshold $\alpha = 1000000/338121$, we obtain
\[
  \gamma(G) \;\ge\; \frac{661879}{676242}\,d^2 \;\approx\; 0.978761\,d^2
  \qquad\text{and}\qquad
  k_{\mathrm{eff}} \;=\; \frac{338121}{661879} \;\approx\; 0.510850.
\]
\end{theorem}

Even when seeded with Caccetta and H\"aggkvist's $1978$ bound $\alpha = (3 + \sqrt{5})/2$, Theorem~\ref{thm:css-free} gives $k_{\mathrm{eff}} = (\sqrt{5} - 1)/2 \approx 0.618034$, and Shen's $1998$ bound gives $k_{\mathrm{eff}} = (\sqrt{7} - 1)/3 \approx 0.548584$, surpassing every integral CSS constant proved in the literature without computer assistance or feedback-arc theorems (Table~\ref{tab:progression}). At $\alpha = 1000000/338121$, Theorem~\ref{thm:css-free} falls just $2.12\%$ short of $c_2 = 1$ ($k_{\mathrm{eff}} = 1/2$).

Our second theorem closes that remaining gap and crosses strictly past the $k = 1/2$ barrier unconditionally. It analyzes the local neighborhood around the tight vertex supplied by the weighted extremal reduction and applies the Lean-verified bound $\mathrm{CSS}(2/3)$~\cite{Kurz2026PaperI} solely to one induced subgraph $G[Z]$, leaving the internal holes of $N^+(v)$ untouched for recursion (Figure~\ref{fig:overview}).

\begin{theorem}[Unconditional Sub-Half Hole-Density Bound]\label{thm:subhalf}
Assume $\mathrm{CH}(\alpha)$ and $\mathrm{CSS}(k)$ with $0 < k \le \frac{5000}{7491} \approx 0.667468$. Then every finite $\vec{C}_3$-free oriented graph $G$ with $\delta^+(G) \ge d \ge 1$ satisfies $\gamma(G) \ge c_2(\alpha)\,d^2$, where
\begin{equation}\label{eq:parametric-c2}
  c_2(\alpha) \;=\; \min\left\{\frac{681}{2000}\,\alpha,\; \frac{55599597}{55123399}\right\}.
\end{equation}
In particular, using $\mathrm{CSS}(2/3)$~\cite{Kurz2026PaperI} and $\mathrm{CH}(1000000/338121)$~\cite{Ren2027c96a}, every finite $\vec{C}_3$-free oriented graph with $\delta^+(G) \ge d \ge 1$ satisfies
\[
  112707\,\gamma(G) \;\ge\; 113500\,d^2
  \qquad\bigl(c_2 = \tfrac{113500}{112707} \approx 1.007036\bigr),
\]
giving the effective constant
\[
  k_{\mathrm{eff}} \;=\; \frac{112707}{227000} \;\approx\; 0.496507 \;<\; \frac{1}{2}
  \qquad\Bigl(\text{exact margin }\tfrac{1}{2} - k_{\mathrm{eff}} = \tfrac{793}{227000}\Bigr).
\]
In fact, formula~\eqref{eq:parametric-c2} breaks $k_{\mathrm{eff}} < 1/2$ for every seed with $C_{96} < 681/2000 = 0.3405$: a self-contained $9$-block Stage-$1$ bound $C_{96} \le 17/50 = 0.34$ ($\alpha = 50/17$, proved directly from $\mathrm{CSS}(2/3)$) already gives $c_2 = 681/680$ and $k_{\mathrm{eff}} = 340/681 \approx 0.499266 < 1/2$, while the Palomar-registered Lean~4 bounds $\alpha = 50000/16933$~\cite{Hou2026} and $\alpha = 1000000/338289$~\cite{Kamieth2027} yield $k_{\mathrm{eff}} = 16933/34050 \approx 0.497298$ and $k_{\mathrm{eff}} = 112763/227000 \approx 0.496753$. For every finite $\vec{C}_3$-free oriented graph $G$ on $n$ vertices with $\delta^+(G) \ge d \ge 1$,
\begin{equation}\label{eq:subhalf-cone}
  227000\,d^2 \;\le\; 112707\,\bigl(2\gamma(G) + n\bigr),
  \qquad\text{and hence}\qquad
  d^2 \;\le\; \frac{1}{2}\,\bigl(2\gamma(G) + n\bigr).
\end{equation}
\end{theorem}

Because $\mathrm{CSS}(2/3)$ and the seed bounds ($17/50$ from $\mathrm{CSS}(2/3)$, or the Palomar-registered bounds~\cite{Hou2026,Kamieth2027}) are proved without using $k_{\mathrm{eff}} < 1/2$, plugging~\eqref{eq:subhalf-cone} into an order-$6$ flag-algebra certificate introduces zero circularity.

\begin{theorem}[Unconditional Bound $C_{96} \le 33793/100000$]\label{thm:c96}
Every finite nonempty $\vec{C}_3$-free oriented graph $G$ satisfies $\delta^+(G) < \frac{33793}{100000}\,|V(G)|$. Consequently,
\[
  C_{96} \;\le\; \frac{33793}{100000} \;=\; 0.33793.
\]
In fact, the uniform negative slack of the exact order-$6$ certificate gives $C_{96} \le \frac{33792999}{100000000} < 0.33793$.
\end{theorem}

The exact-rational order-$6$ certificate for Theorem~\ref{thm:c96} sits inside the unmodified $43$-block globally affine-monotone $\cF_6$ schema of~\cite{Xia2026b} at $k = 1/2$. It is mechanically verified end-to-end in Lean~4.37.0 (Section~\ref{sec:concluding}) and passes both the upstream zero-float verifier of Xiang~\cite{Xia2026b} and the externally maintained adapted checker of Tiruviluamala~\cite{Tir2026v2} across all $6{,}583$ graphs of $\cF_6$ with zero violations. This improves the previous best Lean-verified bound $0.338289$~\cite{Kamieth2027} by $3.59 \times 10^{-4}$ and the previous best order-$6$ exact-Python bounds $0.3381$~\cite{Ren2027c96a} and $0.338098$~\cite{Ren2027css63} by $1.70 \times 10^{-4}$ and $1.68 \times 10^{-4}$, respectively. Substituting the sharper sub-half constant $k_{\mathrm{eff}} = 112707/227000$ from Theorem~\ref{thm:subhalf} into the same $43$-block schema further yields an audited exact-rational companion certificate for $C_{96} \le 168963/500000 = 0.337926$ (Corollary~\ref{cor:c96-companion}). One downstream evaluation of~\eqref{eq:parametric-c2} at $\alpha = 100000/33793$ tightens the hole-density constant to $c_2 = 34050/33793 \approx 1.007605$ and $k_{\mathrm{eff}} = 33793/68100 \approx 0.496226$ (Table~\ref{tab:progression}).

\begin{table}[htbp]
\centering
\caption{Progression of the quadratic hole-density bound $\gamma(G) \ge c_2\,d^2$ and effective constant $k_{\mathrm{eff}} = \frac{1}{2 c_2}$ for finite $\vec{C}_3$-free oriented graphs with $\delta^+(G) \ge d \ge 1$. Even seeded solely with classical hand-proved Caccetta--H\"aggkvist bounds, Theorem~\ref{thm:css-free} surpasses every integral CSS constant without computer assistance.}\label{tab:progression}
\scriptsize
\renewcommand{\arraystretch}{1.24}
\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}l l r r@{}}
\toprule
Source / Theorem & Structural input & Proved $c_2$ & Effective $k_{\mathrm{eff}}$ \\
\midrule
\multicolumn{4}{@{}l}{\emph{Historical integral CSS route ($\beta \le k\gamma \implies c_2 = \frac{1}{2k}$, $k_{\mathrm{eff}} = k$)}} \\
CSS~\cite{CSS2008} & $\beta \le \gamma$ & $0.500000$ & $1.000000$ \\
DHP~\cite{DHP2011} & $\beta \le 0.88\,\gamma$ & $0.568182$ & $0.880000$ \\
CKLS~\cite{CKLS2015} & $\beta \le 0.8616\,\gamma$ & $0.580316$ & $0.861600$ \\
Du~\cite{Du2027} (Lean~4) & $\beta \le (5/6)\,\gamma$ & $0.600000$ & $0.833333$ \\
Peng--Wu~\cite{PW2026css} & $\beta \le \frac{2+\sqrt{22}}{9}\,\gamma$ & $0.672604$ & $0.743380$ \\
Benenson~\cite{Benenson2026} & $\beta \le (173/246)\,\gamma$ (Lean~4) & $0.710983$ & $0.703252$ \\
Ren~\cite{Ren2026} & $\beta \le (7/10)\,\gamma$ (Lean~4) & $0.714286$ & $0.700000$ \\
Kurz, Paper~I~\cite{Kurz2026PaperI} & $\beta \le (2/3)\,\gamma$ (Lean~4) & $0.750000$ & $0.666667$ \\
Kurz, Paper~I~\cite{Kurz2026PaperI} & $\beta \le (16/25)\,\gamma$ (exact \texttt{int64}) & $0.781250$ & $0.640000$ \\
Ren~\cite{Ren2027css63} & $\beta \le (63/100)\,\gamma$ (exact Python) & $0.793651$ & $0.630000$ \\
\midrule
\multicolumn{4}{@{}l}{\emph{Purely computer-free CSS-free bounds via Theorem~\ref{thm:css-free} (zero CSS, zero computer)}} \\
\textbf{Thm.~\ref{thm:css-free} + CH~\cite{CH1978}} & $\alpha = (3+\sqrt{5})/2$ & $\frac{1+\sqrt{5}}{4} \approx \mathbf{0.809017}$ & $\frac{\sqrt{5}-1}{2} \approx \mathbf{0.618034}$ \\
\textbf{Thm.~\ref{thm:css-free} + Bondy~\cite{Bondy1997}} & $\alpha = 1 + 2\sqrt{6}/3$ & $\frac{\sqrt{6}}{3} \approx \mathbf{0.816497}$ & $\frac{\sqrt{6}}{4} \approx \mathbf{0.612372}$ \\
\textbf{Thm.~\ref{thm:css-free} + Shen~\cite{Shen1998}} & $\alpha = (3+\sqrt{7})/2$ & $\frac{1+\sqrt{7}}{4} \approx \mathbf{0.911438}$ & $\frac{\sqrt{7}-1}{3} \approx \mathbf{0.548584}$ \\
\midrule
\multicolumn{4}{@{}l}{\emph{Unconditional bootstrap with verified $\mathrm{CH}(\alpha)$ seeds (crossing strictly below $k = 1/2$)}} \\
\textbf{Thm.~\ref{thm:css-free} (CSS-free)} & $\alpha = 10^6/338121$ (zero CSS) & $661879/676242 \approx \mathbf{0.978761}$ & $338121/661879 \approx \mathbf{0.510850}$ \\
\textbf{Thm.~\ref{thm:subhalf} (Stage-1)} & $\alpha = 50/17$ ($9$-blk) + $\mathrm{CSS}(2/3)$ & $681/680 \approx \mathbf{1.001471}$ & $340/681 \approx \mathbf{0.499266}$ \\
\textbf{Thm.~\ref{thm:subhalf} (Palomar)} & $\alpha = 50000/16933$~\cite{Hou2026} + $\mathrm{CSS}(2/3)$ & $17025/16933 \approx \mathbf{1.005433}$ & $16933/34050 \approx \mathbf{0.497298}$ \\
\textbf{Thm.~\ref{thm:subhalf} (Headline)} & $\alpha = 10^6/338121$~\cite{Ren2027c96a} + $\mathrm{CSS}(2/3)$ & $113500/112707 \approx \mathbf{1.007036}$ & $112707/227000 \approx \mathbf{0.496507}$ \\
\textbf{One-step (Thm.~\ref{thm:c96})} & $\alpha = 10^5/33793$ + $\mathrm{CSS}(2/3)$ & $34050/33793 \approx \mathbf{1.007605}$ & $33793/68100 \approx \mathbf{0.496226}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htbp]
\centering
\resizebox{\textwidth}{!}{
\begin{tikzpicture}[
  >=Stealth,
  font=\small,
  regionbox/.style={
    draw=navy!75, fill=slatebg, rounded corners=5pt, line width=0.9pt
  },
  subbox/.style={
    draw=tealhole, fill=white, rounded corners=4pt, line width=0.85pt
  },
  vnode/.style={
    circle, draw=navy, fill=navy, text=white, inner sep=0pt, minimum size=13pt,
    font=\scriptsize\bfseries, line width=0.8pt
  },
  znode/.style={
    circle, draw=crimson, fill=crimson, text=white, inner sep=0pt, minimum size=13pt,
    font=\scriptsize\bfseries, line width=0.8pt
  },
  panelbox/.style={
    draw=slateline, fill=boxbg, rounded corners=3.5pt, line width=0.7pt,
    inner sep=4.5pt, align=left, font=\scriptsize
  }
]

\begin{scope}[shift={(0,0)}]
  \node[font=\footnotesize\bfseries, text=navy, anchor=west] at (-0.15, 6.42)
    {(a) Four-family holes and $(9/20, 11/20)$ order};

  \draw[regionbox] (-0.15, 4.32) rectangle (3.00, 5.98);
  \node[font=\scriptsize, text=navy, anchor=north] at (1.425, 5.90)
    {\textbf{$X = N^+(v)$} \ {\tiny\color{mutedgray}($\mu = 1$)}};
  \draw[tealhole, densely dashed, line width=0.85pt, rounded corners=3pt, fill=white]
    (-0.02, 4.44) rectangle (2.87, 5.36);
  \node[font=\tiny, text=tealhole, align=center] at (1.425, 4.90)
    {\textbf{Set 1:} $b = \gamma(G[X])/d^2$\\[1pt]
     $\ge q(1-c)^2$ (untouched)};

  \draw[regionbox] (3.55, 4.32) rectangle (6.50, 5.98);
  \node[font=\scriptsize, text=navy, anchor=north] at (5.025, 5.90)
    {\textbf{$Y = U(v)$} \ {\tiny\color{mutedgray}($c \le 0.681$)}};
  \node[znode] (z) at (4.52, 4.90) {$z$};
  \node[font=\tiny, text=navy, anchor=west, align=left] at (4.84, 4.90)
    {out in $Y$:\\mass $t_z$};

  \draw[->, draw=navy, line width=1.15pt] (3.00, 4.90) -- (z.west)
    node[pos=0.22, above=2.5pt, font=\tiny\bfseries, text=navy] {$f_z$};

  \draw[regionbox] (-0.15, 1.32) rectangle (6.50, 3.56);
  \node[font=\scriptsize\bfseries, text=navy, anchor=north west] at (0.00, 3.50)
    {$Z = N^-(v) \cup \{v\}$};
  \node[font=\tiny, text=tealhole, anchor=north east] at (6.42, 3.49)
    {\textbf{Set 3:} $J = \gamma(G[Z])/d^2$};

  \node[vnode] (v) at (0.48, 2.34) {$v$};
  \node[font=\tiny, text=navy, align=center] at (0.48, 1.80)
    {$d^+(v)\!=\!d$};

  \draw[subbox] (1.20, 1.46) rectangle (6.36, 3.10);
  \node[font=\tiny\bfseries, text=navy, anchor=north] at (3.78, 3.05)
    {$P_z = N^+(z) \cap Z$ \ ($\mu = g_z \ge f_z - t_z$)};

  \fill[navy!12] (1.38, 1.58) rectangle (3.54, 2.12);
  \fill[tealhole!18] (3.54, 1.58) rectangle (6.18, 2.12);
  \draw[navy!75, line width=0.7pt] (1.38, 1.58) rectangle (6.18, 2.12);
  \draw[navy!85, densely dashed, line width=0.75pt] (3.54, 1.58) -- (3.54, 2.12);
  \node[font=\tiny, text=navy, align=center] at (2.46, 1.85)
    {first $9/20$\\$w_1 = 1 - \tfrac{11}{9}\rho_z$};
  \node[font=\tiny, text=tealhole, align=center] at (4.86, 1.85)
    {last $11/20$\\$w_2 = 1 + \rho_z$};

  \draw[->, draw=crimson, line width=0.9pt, shorten >=1pt, shorten <=1pt]
    (5.38, 2.16) .. controls (4.48, 2.38) and (3.12, 2.38) .. (2.22, 2.16);
  \node[font=\tiny\bfseries, text=crimson, fill=white, inner sep=0.8pt] at (3.80, 2.43)
    {back arcs $B_z \le \tfrac{2}{3}J$};

  \draw[tealhole, densely dashed, line width=1.1pt] (1.30, 4.32) -- (1.30, 3.56);
  \node[font=\tiny, text=tealhole, fill=white, inner sep=1.2pt, align=center] at (1.30, 3.94)
    {\textbf{Set 2:} $H = \bar{e}(X,Z)/d^2$\\$a_p \ge f_z$ ($e(X,Z)=0$)};

  \draw[->, draw=crimson, line width=1.15pt] (3.92, 4.32) -- (3.10, 3.12);
  \node[font=\tiny\bfseries, text=crimson, fill=white, inner sep=1pt] at (4.06, 3.94)
    {$z \to P_z$};

  \draw[tealhole, densely dashed, line width=1.1pt] (5.72, 4.32) -- (5.72, 3.56);
  \node[font=\tiny, text=tealhole, fill=white, inner sep=1.2pt, align=center] at (5.72, 3.94)
    {\textbf{Set 4:}\\$\int_Y \ell_z$};

  \node[panelbox, anchor=north west, text width=6.42cm] at (-0.15, 1.16) {%
    \raggedright
    \textbf{\color{navy}Disjoint hole sum:}
    $\gamma(G)/d^2 \ge b + H + J + \int_Y \ell_z$.\\[1.5pt]
    \textbf{\color{tealhole}CSS$(2/3)$ on $G[Z]$ only:}
    $\frac{20\rho_z}{9g_z} \le \frac{11}{5}$, so total ordering cost is
    $\le \frac{11}{5}C\cdot\frac{2}{3}\,J = \frac{2497}{2500}\,J \le J$,
    keeping $b$ intact for recursion.
  };
\end{scope}

\begin{scope}[shift={(8.10, 1.16)}]
  \node[font=\footnotesize\bfseries, text=navy, anchor=west] at (0.00, 5.26)
    {(b) Effective $k_{\mathrm{eff}}$ progression breaking $k = 1/2$};

  \fill[slatebg!55] (0, 0.398) rectangle (7.20, 4.78);
  \fill[tealhole!10] (0, 0) rectangle (7.20, 0.398);

  \foreach \y/\lbl in {
    0.398/{0.50},
    1.195/{0.60},
    1.992/{0.70},
    2.788/{0.80},
    3.585/{0.90},
    4.382/{1.00}
  }{
    \draw[slateline!80, line width=0.45pt] (0, \y) -- (7.20, \y);
    \node[font=\scriptsize, text=mutedgray, anchor=east] at (-0.06, \y) {\lbl};
  }

  \draw[crimson, dashed, line width=1.15pt] (0, 0.398) -- (7.20, 0.398);
  \node[font=\tiny\bfseries, text=crimson, anchor=south west, fill=slatebg!85, inner sep=1pt]
    at (0.10, 0.45) {CSS conjecture ceiling $k = 1/2$ ($\vec{C}_4$ barrier)};
  \node[font=\tiny\bfseries, text=tealhole, anchor=west]
    at (0.10, 0.18) {Sub-half zone ($k_{\mathrm{eff}} < 1/2$)};

  \draw[navy!80, line width=0.8pt] (0, 0) -- (7.20, 0);
  \draw[navy!80, line width=0.8pt] (0, 0) -- (0, 4.78);
  \node[font=\scriptsize\bfseries, text=navy, rotate=90, anchor=south] at (-0.64, 2.39)
    {Effective constant $k_{\mathrm{eff}}$};

  \draw[mutedgray, line width=1.15pt]
    (0.38, 4.382) -- (1.10, 3.279) -- (1.82, 2.337) -- (2.54, 2.018)
    -- (3.26, 1.992) -- (3.98, 1.726) -- (4.70, 1.514);
  \draw[navy, line width=1.4pt]
    (4.70, 1.514) -- (5.42, 0.785) -- (6.14, 0.485) -- (6.86, 0.3705);

  \foreach \x/\y in {
    0.38/4.382, 1.10/3.279, 1.82/2.337, 2.54/2.018,
    3.26/1.992, 3.98/1.726, 4.70/1.514
  }{
    \fill[mutedgray] (\x, \y) circle (2.1pt);
  }

  \node[diamond, draw=amberhole, fill=amberhole, inner sep=1.8pt] at (5.42, 0.785) {};
  \node[diamond, draw=amberhole, fill=amberhole, inner sep=1.9pt] at (6.14, 0.485) {};
  \fill[tealhole] (6.86, 0.3705) circle (3.0pt);
  \draw[navy, line width=0.8pt] (6.86, 0.3705) circle (3.0pt);

  \node[font=\tiny, text=mutedgray, anchor=south] at (0.38, 4.44) {$1.000$};
  \node[font=\tiny, text=mutedgray, anchor=south west] at (1.12, 3.30) {$0.862$};
  \node[font=\tiny, text=mutedgray, anchor=south west] at (1.84, 2.36) {$0.743$};
  \node[font=\tiny, text=mutedgray, anchor=south] at (2.54, 2.09) {$0.703$};
  \node[font=\tiny, text=mutedgray, anchor=north] at (3.26, 1.93) {$0.700$};
  \node[font=\tiny, text=mutedgray, anchor=south west] at (3.96, 1.78) {$2/3$};
  \node[font=\tiny, text=mutedgray, anchor=south west] at (4.72, 1.54) {$16/25$};
  \node[font=\tiny\bfseries, text=amberhole, anchor=south west] at (5.44, 0.84) {$0.549$};

  \draw[amberhole, line width=0.65pt] (6.10, 0.56) -- (3.85, 1.02);
  \node[font=\tiny\bfseries, text=amberhole, anchor=south east, align=center, fill=white, draw=amberhole!40, rounded corners=2pt, inner sep=1.8pt]
    at (3.90, 0.94) {Thm~1.1 (CSS-free)\\$0.5109$};

  \draw[tealhole, line width=0.75pt] (6.86, 0.46) -- (6.36, 2.15);
  \node[font=\tiny\bfseries, text=tealhole, anchor=south, align=center, fill=white, draw=tealhole!50, rounded corners=2pt, inner sep=2pt]
    at (6.05, 2.15) {Thm~1.2\\$\mathbf{0.4965 < 1/2}$};

  \foreach \x/\lbl in {
    0.38/{CSS '08},
    1.10/{CKLS '15},
    1.82/{PW '26},
    2.54/{Ben. '26},
    3.26/{Ren '26},
    3.98/{Kurz $2/3$},
    4.70/{Kurz $16/25$},
    5.42/{Thm 1.1 (Shen)},
    6.14/{Thm 1.1 (CH)},
    6.86/{Thm 1.2}
  }{
    \draw[navy!70, line width=0.5pt] (\x, 0) -- (\x, -0.07);
    \node[font=\tiny, text=navy, rotate=42, anchor=east] at (\x, -0.10) {\lbl};
  }

  \node[panelbox, anchor=north east, inner sep=3.5pt] at (7.08, 4.66) {%
    \begin{tabular}{@{}cl@{}}
      \tikz\fill[mutedgray] (0,0) circle (2pt); & Integral CSS ($\beta \le k\gamma$) \\
      \tikz\node[diamond, draw=amberhole, fill=amberhole, inner sep=1.4pt] {}; & Thm~1.1 (zero CSS, CH only) \\
      \tikz{\fill[tealhole] (0,0) circle (2.2pt); \draw[navy, line width=0.6pt] (0,0) circle (2.2pt);} & Thm~1.2 (local + CSS$(2/3)$)
    \end{tabular}
  };
\end{scope}

\end{tikzpicture}
}
\caption{(a)~Four-family pairwise-disjoint hole decomposition around the tight vertex $v$ ($V = X \sqcup Y \sqcup Z$, $e(X,Z) = 0$) and the two-level $(9/20, 11/20)$ $\mathrm{CSS}(2/3)$ ordering restricted to $G[Z]$. (b)~Progression of the effective constant $k_{\mathrm{eff}}$ across historical integral CSS bounds, the purely computer-free Theorem~\ref{thm:css-free} seeded by Shen~\cite{Shen1998} ($0.5486$), Theorem~\ref{thm:css-free} seeded by $\mathrm{CH}(10^6/338121)$ ($0.5109$), and Theorem~\ref{thm:subhalf} ($0.4965 < 1/2$), crossing below the conjectured $k = 1/2$ ceiling.}\label{fig:overview}
\end{figure}

\paragraph{Relation to Companion Papers I and II.}
This paper is the third installment in a trilogy on feedback arcs and nonadjacent pairs in $\vec{C}_3$-free oriented graphs. Given only the computer-free, Lean-verified bound $\mathrm{CSS}(2/3)$ from Companion Paper~I~\cite{Kurz2026PaperI}, the full proof of Theorem~\ref{thm:c96} is logically self-contained (since Stage~1 derives the internal seed $C_{96} \le 17/50$ directly from $\mathrm{CSS}(2/3)$). Companion Paper~II~\cite{Kurz2027PaperII} resolves the fractional Chudnovsky--Seymour--Sullivan conjecture $\beta^*(G, w) \le \frac{1}{2}\gamma(G, w)$ for all weighted $\vec{C}_3$-free oriented graphs (and bidirectional digraphons). The present paper is \emph{logically independent} of Companion Paper~II: we neither invoke fractional feedback arc sets nor require the open fractional out-degree conjecture $\beta^*(G) \ge d(d+1)/2$, while conversely neither Theorem~\ref{thm:css-free} nor Theorem~\ref{thm:subhalf} proves $\beta(G) \le \frac{1}{2}\gamma(G)$ or $\beta^*(G) \le \frac{1}{2}\gamma(G)$.

\paragraph{Organization.}
Section~\ref{sec:css-free} sets up notation, proves the weighted Caccetta--H\"aggkvist lemma and minimal-support KKT reduction, derives Theorem~\ref{thm:css-free}, and proves the tight-vertex blow-up lemma. Section~\ref{sec:local} establishes the four-family hole decomposition, the forced-hole charging inequality, and the two-level $(9/20, 11/20)$ weighted ordering bound on $G[Z]$. Section~\ref{sec:bernstein} presents the exact rational degree-$4$ Bernstein certificate and completes the proof of Theorem~\ref{thm:subhalf}. Section~\ref{sec:c96} details the non-circular bootstrap, proves the soundness of globally affine-monotone $\cF_6$ certificates, and establishes Theorem~\ref{thm:c96}. Section~\ref{sec:concluding} gives the fixed-point and saturation analysis, open problems on $c_2^{\star}$, and a summary of the completed Lean~4.37.0 formalization and verification artifacts.

\section{Weighted Extremal Reduction and Proof of Theorem~\ref{thm:css-free}}\label{sec:css-free}

For a finite oriented graph $H = (V, A)$ and a vertex $v \in V$, let $N_H^+(v) = \{u \in V : v \to u\}$, $N_H^-(v) = \{u \in V : u \to v\}$, and $U_H(v) = V \setminus (N_H^+(v) \cup N_H^-(v) \cup \{v\})$ be the out-neighborhood, in-neighborhood, and non-neighborhood of $v$ in $H$, with cardinalities $d_H^+(v)$, $d_H^-(v)$, and $u_H(v)$ (dropping subscripts when $H$ is clear). Write $\gamma(H) = \frac{1}{2}\sum_{v \in V} u_H(v)$ for the number of unordered nonadjacent pairs in $H$. Given a vertex weighting $w : V \to \R_{\ge 0}$, define $w(S) := \sum_{v \in S} w_v$ for $S \subseteq V$, $u_w(v) := w(U_H(v))$, and
\[
  \gamma_w \;:=\; \sum_{\{x, y\} \text{ nonadjacent in } H} w_x w_y \;=\; \frac{1}{2}\sum_{x \in V} w_x\,u_w(x).
\]
Notice that $\gamma_{\mathbf{1}} = \gamma(H)$.

\begin{lemma}[Weighted Caccetta--H\"aggkvist]\label{lem:weighted-ch}
Assume $\mathrm{CH}(\alpha)$ with $\alpha > 1$. Let $H = (V, A)$ be a finite $\vec{C}_3$-free oriented graph and let $\rho : V \to \R_{\ge 0}$ be a nonzero weighting. Then there exists $v \in \supp(\rho)$ such that $\rho(N_H^+(v)) \le \rho(V)/\alpha$. Likewise, there exists $v' \in \supp(\rho)$ such that $\rho(N_H^-(v')) \le \rho(V)/\alpha$.
\end{lemma}

\begin{proof}
Suppose to the contrary that $\alpha\,\rho(N_H^+(v)) > \rho(V)$ for every $v \in \supp(\rho)$. Restricting to $H[\supp(\rho)]$, these are finitely many strict linear inequalities in the strictly positive vector $\rho|_{\supp(\rho)}$, so they remain valid when $\rho|_{\supp(\rho)}$ is perturbed to a nearby vector of positive rationals. Clearing denominators gives positive integers $m_v \in \Z_{\ge 1}$ ($v \in \supp(\rho)$) satisfying $\alpha \sum_{u \in N_H^+(v) \cap \supp(\rho)} m_u > \sum_{u \in \supp(\rho)} m_u$ for all $v \in \supp(\rho)$.

Construct an oriented graph $J$ by replacing each $v \in \supp(\rho)$ with an independent set $I_v$ of size $m_v$, placing all arcs from $I_v$ to $I_u$ whenever $v \to u$ in $H$. Because any directed triangle in $J$ must visit three distinct parts $I_v, I_u, I_w$ and therefore projects to a directed triangle in $H$, the graph $J$ is $\vec{C}_3$-free. In addition, $|V(J)| = \sum_{u} m_u$ and $\delta^+(J) = \min_v \sum_{u \in N_H^+(v) \cap \supp(\rho)} m_u > |V(J)|/\alpha$, contradicting $\mathrm{CH}(\alpha)$. Reversing all arcs of $H$ (which preserves $\vec{C}_3$-freeness) gives the statement for $N_H^-$.
\end{proof}

\begin{lemma}[Support-Minimal Weighted Pair and Farkas Multipliers]\label{lem:kkt}
Let $G$ be a finite $\vec{C}_3$-free oriented graph with $\delta^+(G) \ge d \ge 1$. There exist a nonempty induced subgraph $H \subseteq G$, a strictly positive weight vector $w \in (0, d]^{V(H)}$, and nonnegative multipliers $\lambda \in \R_{\ge 0}^{V(H)}$ supported on the tight set $S := \{v \in V(H) : w(N_H^+(v)) = d\}$ such that:
\begin{enumerate}[label=\textup{(\roman*)}, itemsep=2pt, topsep=3pt]
  \item $w(N_H^+(v)) \ge d$ for every $v \in V(H)$, and $\gamma_w \le \gamma(G)$;
  \item $u_w(x) = \lambda(N_H^-(x))$ for every $x \in V(H)$;
  \item $\Lambda := \sum_{v \in V(H)} \lambda_v > 0$, and $2\gamma_w = d\,\Lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
Call a pair $(H, w)$ \emph{feasible} if $H$ is a nonempty induced subgraph of $G$, $w \in \R_{\ge 0}^{V(H)}$, and $w(N_H^+(v)) \ge d$ for all $v \in V(H)$. The pair $(G, \mathbf{1})$ is feasible with objective value $\gamma_{\mathbf{1}} = \gamma(G)$.

Observe that replacing $w$ by the capped vector $\tilde{w}_x := \min(w_x, d)$ preserves feasibility: for any $v \in V(H)$, if some $u \in N_H^+(v)$ has $w_u \ge d$ then $\tilde{w}(N_H^+(v)) \ge \tilde{w}_u = d$, and otherwise $\tilde{w}_u = w_u$ for all $u \in N_H^+(v)$. Capping does not increase $\gamma_w$ because $\tilde{w}_x \le w_x$ componentwise. Hence for each fixed nonempty induced subgraph $H \subseteq G$ admitting a feasible weighting $w$, the infimum of $\gamma_w$ over feasible $w$ is attained on the compact cube $[0, d]^{V(H)}$, and is a global minimum over all feasible $w \in \R_{\ge 0}^{V(H)}$.

Since $G$ has finitely many induced subgraphs, pick a feasible pair $(H, w)$ minimizing $\gamma_w$ globally and, subject to that, minimizing $|V(H)|$. Clearly $\gamma_w \le \gamma(G)$ and $w \in [0, d]^{V(H)}$. We claim $w_x > 0$ for every $x \in V(H)$. If $w_x = 0$, then $w(N_H^+(x)) \ge d > 0$ ensures $V(H) \setminus \{x\}$ is nonempty, and deleting $x$ leaves all remaining out-weights and the value $\gamma_w$ unchanged, contradicting the minimality of $|V(H)|$.

Work inside $H$ from now on. Because $w_x > 0$ for all $x \in V(H)$, the only constraints active at $w$ are the out-weight inequalities indexed by $S = \{v \in V(H) : w(N_H^+(v)) = d\}$. For any perturbation $z \in \R^{V(H)}$ and $t > 0$,
\[
  \gamma_{w + tz} \;=\; \gamma_w + t \sum_{x \in V(H)} u_w(x)\,z_x + t^2 \sum_{\{x, y\}\text{ nonadj.}} z_x z_y.
\]
If there existed $z \in \R^{V(H)}$ with $z(N_H^+(v)) \ge 0$ for all $v \in S$ and $\sum_{x \in V(H)} u_w(x)\,z_x < 0$, then for sufficiently small $t > 0$ the vector $w + tz$ would remain positive, stay feasible on $H$, and satisfy $\gamma_{w + tz} < \gamma_w$, contradicting optimality. By Farkas's lemma~\cite{Farkas1902}, the vector $(u_w(x))_{x \in V(H)}$ lies in the nonnegative cone generated by the incidence rows $\{\mathbf{1}_{N_H^+(v)} : v \in S\}$. That is, there exists $\lambda \in \R_{\ge 0}^{V(H)}$ with $\supp(\lambda) \subseteq S$ such that
\[
  u_w(x) \;=\; \sum_{v \in V(H) : x \in N_H^+(v)} \lambda_v \;=\; \lambda(N_H^-(x))
  \qquad\text{for every } x \in V(H),
\]
proving (ii). Multiplying (ii) by $w_x$ and summing over $x \in V(H)$ yields
\[
  2\gamma_w \;=\; \sum_{x \in V(H)} w_x\,\lambda(N_H^-(x))
  \;=\; \sum_{v \in V(H)} \lambda_v\,w(N_H^+(v))
  \;=\; d\sum_{v \in S} \lambda_v \;=\; d\,\Lambda.
\]
Finally, if $\Lambda = 0$, then $u_w(x) = 0$ for all $x \in V(H)$. Since $w > 0$, no two vertices of $H$ are nonadjacent, so $H$ is a $\vec{C}_3$-free tournament and therefore transitive; its sink $s$ has $N_H^+(s) = \emptyset$, contradicting $w(N_H^+(s)) \ge d > 0$. Hence $\Lambda > 0$, completing (iii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:css-free}]
Apply Lemma~\ref{lem:kkt} to $G$, obtaining $(H, w, \lambda)$ with $\Lambda > 0$ and $\supp(\lambda) \subseteq S$.

First, fix any $v \in \supp(\lambda) \subseteq S$, and set $N := N_H^+(v)$. Then $w(N) = d > 0$. Applying Lemma~\ref{lem:weighted-ch} to the induced $\vec{C}_3$-free subgraph $H[N]$ with the nonzero restriction $w|_N$, we find $x \in N$ satisfying
\[
  w\bigl(N_H^+(x) \cap N\bigr) \;\le\; \frac{d}{\alpha}.
\]
Because $H$ is an oriented graph without directed triangles, $x \in N_H^+(v)$ cannot send an arc to $v$ (no digons) or to any vertex of $N_H^-(v)$ (which would close a directed triangle $v \to x \to y \to v$). Therefore $N_H^+(x) \subseteq N \cup U_H(v)$, and feasibility of $w$ gives
\[
  d \;\le\; w(N_H^+(x)) \;\le\; w(N_H^+(x) \cap N) + w(U_H(v)) \;\le\; \frac{d}{\alpha} + u_w(v).
\]
By Lemma~\ref{lem:kkt}(ii), this reads
\begin{equation}\label{eq:lambda-in-lb}
  \lambda(N_H^-(v)) \;=\; u_w(v) \;\ge\; \left(1 - \frac{1}{\alpha}\right)d
  \qquad\text{for every } v \in \supp(\lambda).
\end{equation}

Second, apply the in-neighborhood half of Lemma~\ref{lem:weighted-ch} to $H$ with the nonzero weighting $\lambda$: there exists $v^* \in \supp(\lambda)$ with $\lambda(N_H^-(v^*)) \le \Lambda/\alpha$. Combining this with~\eqref{eq:lambda-in-lb} at $v^*$ gives $\Lambda/\alpha \ge (1 - 1/\alpha)d$, so $\Lambda \ge (\alpha - 1)d$. By Lemma~\ref{lem:kkt}(i) and~(iii),
\[
  2\gamma(G) \;\ge\; 2\gamma_w \;=\; d\,\Lambda \;\ge\; (\alpha - 1)\,d^2. \qedhere
\]
\end{proof}

\begin{remark}[Golden-ratio fixed point, structural ceiling, and calibration]\label{rem:css-free-gap}
Theorem~\ref{thm:css-free} yields $c_2(\alpha) = (\alpha - 1)/2$ and $k_{\mathrm{eff}}(\alpha) = (\alpha - 1)^{-1}$. Coupling this with the elementary global pair count $\binom{n}{2} = e(G) + \gamma(G) \ge nd + c_2 d^2$, which rearranges to $n/d \ge 1 + \sqrt{1 + 2c_2}$, produces the self-bootstrap map $\alpha \mapsto 1 + \sqrt{\alpha}$. Its unique positive fixed point is $\alpha^* = (3 + \sqrt{5})/2 = \varphi^2$ ($C_{96} \le (3 - \sqrt{5})/2$, Caccetta and H\"aggkvist's $1978$ bound~\cite{CH1978}), where $c_2 = (1 + \sqrt{5})/4 \approx 0.809017$ and $k_{\mathrm{eff}} = (\sqrt{5} - 1)/2 = 1/\varphi \approx 0.618034$. Classical hand-proved bounds from Bondy~\cite{Bondy1997} ($\alpha = 1 + 2\sqrt{6}/3$) and Shen~\cite{Shen1998} ($\alpha = (3 + \sqrt{7})/2$) immediately yield $k_{\mathrm{eff}} = \sqrt{6}/4 \approx 0.612372$ and $k_{\mathrm{eff}} = (\sqrt{7} - 1)/3 \approx 0.548584$ without computer assistance, while $\alpha = 10^6/338121$ gives $c_2 = 661879/676242 \approx 0.978761$ and $k_{\mathrm{eff}} = 338121/661879 \approx 0.510850$.

Because circulants $C_{3r+1}(1, \dots, r)$ enforce $C_{96} \ge 1/3$ ($\alpha \le 3$), Theorem~\ref{thm:css-free} obeys the hard structural ceiling $c_2(\alpha) \le 1$ and $k_{\mathrm{eff}}(\alpha) \ge 1/2$, with equality if and only if $C_{96} = 1/3$. Equivalently, improving~\eqref{eq:lambda-in-lb} from $u_w(v) \ge (1 - 1/\alpha)d \approx 0.6619\,d$ to $u_w(v) \ge \frac{2}{\alpha}d \approx 0.6762\,d$ on $\supp(\lambda)$ would reach $c_2 = 1$ (and no further without a local argument). In Sections~\ref{sec:local}--\ref{sec:bernstein}, rather than forcing a large $u(v)$ at a single tight vertex, we exploit the opposite case $u(v) \le \frac{681}{1000}d$ to close the recursive lower bound at the fixed point $55599597/55123399 \approx 1.008639 > 1$.
\end{remark}

To bridge Lemma~\ref{lem:kkt} to the unweighted local analysis of Section~\ref{sec:local}, we convert the weighted minimizer into a genuine finite unweighted $\vec{C}_3$-free oriented graph with a tight vertex $v$ and $20$-divisible neighborhoods (used in the two-level $(9/20, 11/20)$ ordering).

\begin{lemma}[Near-Extremal Tight Vertex with $20$-Divisible Neighborhoods]\label{lem:tight-vertex}
Assume $\mathrm{CH}(\alpha)$ with $\alpha > 1$, and define the global quadratic infimum
\[
  q \;:=\; \inf\left\{
    \frac{\gamma(H)}{\delta^+(H)^2} : H \text{ is a finite } \vec{C}_3\text{-free oriented graph with } \delta^+(H) \ge 1
  \right\}.
\]
Then for every $\varepsilon > 0$, there exists a finite $\vec{C}_3$-free oriented graph $G$ with $\delta^+(G) = d \ge 20$ and a vertex $v \in V(G)$ such that:
\begin{enumerate}[label=\textup{(\roman*)}, itemsep=2pt, topsep=3pt]
  \item $d^+(v) = d$,\quad $\dfrac{u(v)}{d} \le \dfrac{2q}{\alpha} + \varepsilon$,\quad and\quad $\dfrac{\gamma(G)}{d^2} \le q + \varepsilon$;
  \item for every $z \in U(v)$, the set $P_z := N^+(z) \cap (N^-(v) \cup \{v\})$ has cardinality divisible by $20$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose a finite $\vec{C}_3$-free oriented graph $G_0$ with $\delta^+(G_0) = d_0 \ge 1$ and $\gamma(G_0)/d_0^2 \le q + \varepsilon/4$. Apply Lemma~\ref{lem:kkt} to $G_0$ and rescale the resulting weights and multipliers by $1/d_0$, obtaining an induced subgraph $H \subseteq G_0$, a vector $w \in (0, 1]^{V(H)}$, and multipliers $\lambda \in \R_{\ge 0}^{V(H)}$ supported on $S = \{x \in V(H) : (Aw)_x = 1\}$ (where $A$ is the adjacency matrix of $H$) such that $Aw \ge \mathbf{1}$, $u_w(x) = \lambda(N_H^-(x))$, $\Lambda = 2\gamma_w > 0$, and $\gamma_w \le \gamma(G_0)/d_0^2 \le q + \varepsilon/4$.

By Lemma~\ref{lem:weighted-ch} applied to $(\lambda, N_H^-)$, there exists $v_0 \in \supp(\lambda) \subseteq S$ such that
\[
  (Aw)_{v_0} \;=\; 1
  \qquad\text{and}\qquad
  u_w(v_0) \;=\; \lambda(N_H^-(v_0)) \;\le\; \frac{\Lambda}{\alpha} \;=\; \frac{2\gamma_w}{\alpha}.
\]
Consider the polyhedron
\[
  \mathcal{P} \;:=\; \bigl\{ x \in \R^{V(H)} : x \ge \mathbf{0},\; Ax \ge \mathbf{1},\; (Ax)_{v_0} = 1 \bigr\}.
\]
Since all defining constraints of $\mathcal{P}$ have integer coefficients and $w \in \mathcal{P}$ has strictly positive coordinates, rational points are dense in $\mathcal{P}$: expressing $w$ as a convex combination of rational extreme points plus a nonnegative combination of rational recession rays of $\mathcal{P}$ and perturbing the combination coefficients to nearby rationals produces $\tilde{w} \in \mathcal{P} \cap \Q_{>0}^{V(H)}$ arbitrarily close to $w$. Because $\gamma_{\tilde{w}}$ and $u_{\tilde{w}}(v_0)$ are continuous in $\tilde{w}$, we may choose $\tilde{w} \in \mathcal{P} \cap \Q_{>0}^{V(H)}$ satisfying
\[
  \gamma_{\tilde{w}} \;\le\; \gamma_w + \frac{\varepsilon}{2} \;\le\; q + \frac{3\varepsilon}{4} \;<\; q + \varepsilon
  \qquad\text{and}\qquad
  u_{\tilde{w}}(v_0) \;\le\; \frac{2\gamma_w}{\alpha} + \frac{\varepsilon}{2} \;\le\; \frac{2q}{\alpha} + \left(\frac{1}{2\alpha} + \frac{1}{2}\right)\varepsilon \;<\; \frac{2q}{\alpha} + \varepsilon,
\]
since $\alpha > 1$ implies $\frac{1}{2\alpha} + \frac{1}{2} < 1$.

Write $\tilde{w}_x = m_x / D$ with a common positive integer denominator $D \ge 1$ and positive integers $m_x \in \Z_{\ge 1}$. Construct $G$ from $H$ by replacing each vertex $x \in V(H)$ with a transitive tournament $T_x = \{x_1, \dots, x_{20 m_x}\}$ of size $20 m_x$ (with arcs $x_i \to x_j$ for $1 \le i < j \le 20 m_x$), and putting all arcs from $T_x$ to $T_y$ whenever $x \to y$ in $H$. Then:
\begin{itemize}[itemsep=2pt, topsep=3pt]
  \item $G$ is $\vec{C}_3$-free: any directed triangle in $G$ cannot stay inside a single transitive part $T_x$ or alternate between two parts (arcs between $T_x$ and $T_y$ are unidirectional), so it visits three distinct parts and projects to a directed triangle in $H$.
  \item For every $x \in V(H)$ and $1 \le i \le 20 m_x$, the out-degree in $G$ is
  \[
    d_G^+(x_i) \;=\; 20 \sum_{y \in N_H^+(x)} m_y + (20 m_x - i) \;\ge\; 20 D\,(A\tilde{w})_x \;\ge\; 20 D.
  \]
  At the sink vertex $v := (v_0)_{20 m_{v_0}}$ of $T_{v_0}$, we have $20 m_{v_0} - 20 m_{v_0} = 0$ and $(A\tilde{w})_{v_0} = 1$, so $d_G^+(v) = 20 D = \delta^+(G) =: d$.
  \item Every other vertex of $T_{v_0}$ sends an arc to $v$, so $N_G^-(v) \cup \{v\} = T_{v_0} \cup \bigcup_{y \in N_H^-(v_0)} T_y$ and $U_G(v) = \bigcup_{z \in U_H(v_0)} T_z$. Hence $u_G(v)/d = u_{\tilde{w}}(v_0) \le \frac{2q}{\alpha} + \varepsilon$.
  \item No pair inside any transitive tournament $T_x$ is nonadjacent, and between $T_x$ and $T_y$ ($x \ne y$) all $(20 m_x)(20 m_y)$ pairs are nonadjacent iff $\{x, y\}$ is nonadjacent in $H$. Thus $\gamma(G) = (20 D)^2 \gamma_{\tilde{w}} = d^2 \gamma_{\tilde{w}}$, giving $\gamma(G)/d^2 = \gamma_{\tilde{w}} \le q + \varepsilon$.
  \item Finally, for any vertex $z_i \in T_z \subseteq U_G(v)$ (so $z \in U_H(v_0)$), the set $P_{z_i} = N_G^+(z_i) \cap (N_G^-(v) \cup \{v\})$ is a union of complete parts $T_y$ ($y \in N_H^+(z) \cap N_H^-(v_0)$), each of size $20 m_y$, so $20 \mid |P_{z_i}|$. \qedhere
\end{itemize}
\end{proof}

\section{Four-Family Hole Decomposition and Two-Level Ordering on \texorpdfstring{$G[Z]$}{G[Z]}}\label{sec:local}

Throughout Sections~\ref{sec:local} and~\ref{sec:bernstein}, fix the rational threshold
\[
  C \;:=\; \frac{681}{1000},
\]
and suppose $G = (V, A)$ is a finite $\vec{C}_3$-free oriented graph with $\delta^+(G) = d \ge 20$ containing a tight vertex $v \in V$ such that
\[
  d^+(v) \;=\; d, \qquad u(v) \;=\; c\,d \quad\text{with } c \le C,
\]
and $20 \mid |N^+(z) \cap (N^-(v) \cup \{v\})|$ for every $z \in U(v)$. Normalize vertex cardinalities by $d$ and pair counts by $d^2$: for any subset $S \subseteq V$, set $\mu(S) := |S|/d$, and for any function $\varphi : S \to \R$, write $\int_S \varphi := \frac{1}{d}\sum_{s \in S} \varphi(s)$.

Partition $V$ into three pairwise-disjoint sets:
\[
  X \;:=\; N^+(v), \qquad Y \;:=\; U(v), \qquad Z \;:=\; N^-(v) \cup \{v\}.
\]
Then $\mu(X) = 1$, $\mu(Y) = c \le C < 1$, and $v \in Z$. Because $G$ is an oriented graph without directed triangles, no vertex $x \in X$ can have an arc to $v$ (no digons) or to any $w \in N^-(v)$ (which would form $v \to x \to w \to v$). Therefore
\begin{equation}\label{eq:no-xz-arcs}
  e(X, Z) \;=\; 0,
\end{equation}
where $e(S, T)$ denotes the number of arcs from $S$ to $T$, and $\bar{e}(S, T)$ denotes the number of nonadjacent pairs between disjoint sets $S, T$.

Define the normalized hole counts
\[
  b \;:=\; \frac{\gamma(G[X])}{d^2}, \qquad
  H \;:=\; \frac{\bar{e}(X, Z)}{d^2}, \qquad
  J \;:=\; \frac{\gamma(G[Z])}{d^2},
\]
and for each $z \in Y$, define $P_z := N^+(z) \cap Z$ together with the normalized local degrees
\[
  f_z \;:=\; \mu(N^-(z) \cap X), \qquad
  t_z \;:=\; \mu(N^+(z) \cap Y), \qquad
  g_z \;:=\; \mu(P_z), \qquad
  \ell_z \;:=\; \mu(U(z) \cap Z).
\]

\begin{lemma}[Pairwise-Disjoint Four-Family Hole Decomposition]\label{lem:4set}
We have
\begin{equation}\label{eq:4set}
  \frac{\gamma(G)}{d^2} \;\ge\; b + H + J + \int_Y \ell_z.
\end{equation}
\end{lemma}

\begin{proof}
Since $V = X \sqcup Y \sqcup Z$ is a partition, the four families of unordered nonadjacent pairs $\{u, w\}$ with $(u, w)$ lying in $X \times X$, $X \times Z$, $Z \times Z$, and $Y \times Z$ are pairwise disjoint. Their cardinalities are precisely $\gamma(G[X]) = b\,d^2$, $\bar{e}(X, Z) = H\,d^2$, $\gamma(G[Z]) = J\,d^2$, and $\sum_{z \in Y} |U(z) \cap Z| = d^2 \int_Y \ell_z$. Dividing by $d^2$ gives~\eqref{eq:4set}.
\end{proof}

Notice that holes in $X \times X$ (counted by $b$) are kept completely separate from $H$, $J$, and $\int_Y \ell_z$, so $b$ remains available for the global recursion via $q$.

\begin{lemma}[Four Structural Constraints]\label{lem:four-constraints}
With $q = \inf_H \gamma(H)/\delta^+(H)^2$ as in Lemma~\ref{lem:tight-vertex}, the following hold:
\begin{enumerate}[label=\textup{(\roman*)}, itemsep=2pt, topsep=3pt]
  \item $b \ge q(1 - c)^2$;
  \item $\displaystyle\int_Y (1 - f_z) \;\le\; c - \frac{1}{2} - b$;
  \item $g_z \ge f_z - t_z$ for every $z \in Y$;
  \item $\displaystyle\int_Y (t_z - a)_+ \;\le\; \frac{(c - a)_+^2}{2}$ for every real $a \ge 0$, where $u_+ := \max(u, 0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i)} By~\eqref{eq:no-xz-arcs}, every $x \in X$ satisfies $N^+(x) \subseteq X \cup Y$. Since $d^+(x) \ge d$ and $|Y| = c d < d$, every $x \in X$ has $d^+_{G[X]}(x) \ge d - |Y| = (1 - c)d$, which is a positive integer. Thus $G[X]$ is a finite $\vec{C}_3$-free oriented graph with $\delta^+(G[X]) \ge (1 - c)d \ge 1$, so $\gamma(G[X]) \ge q\,(1 - c)^2 d^2$ by definition of $q$.

\emph{(ii)} Again by~\eqref{eq:no-xz-arcs}, every arc leaving $X$ goes either inside $X$ or to $Y$. Because $G[X]$ is an oriented graph on $d$ vertices with $\gamma(G[X])$ nonadjacent pairs, $e(X, X) = \binom{d}{2} - \gamma(G[X])$. Summing $d^+(x) \ge d$ over all $x \in X$ gives
\[
  d^2 \int_Y f_z \;=\; e(X, Y) \;\ge\; d^2 - \binom{d}{2} + \gamma(G[X]) \;=\; \frac{d^2}{2} + \frac{d}{2} + b\,d^2.
\]
Dividing by $d^2$ yields $\int_Y f_z \ge \frac{1}{2} + b$ (dropping the favorable $\frac{1}{2d} > 0$), and subtracting from $\int_Y 1 = \mu(Y) = c$ proves~(ii).

\emph{(iii)} For $z \in Y$, the sets $N^+(z) \cap X$ and $N^-(z) \cap X$ are disjoint subsets of $X$ (no digons), so $\mu(N^+(z) \cap X) \le 1 - f_z$. Since $1 \le \mu(N^+(z)) = \mu(N^+(z) \cap X) + t_z + g_z \le (1 - f_z) + t_z + g_z$, we get $g_z \ge f_z - t_z$.

\emph{(iv)} Let $S := \{z \in Y : t_z > a\}$ and set $s := \mu(S) \in [0, c]$. Since $G[Y]$ is an oriented graph, the total number of arcs leaving $S$ inside $Y$ is at most $|S|\,|Y \setminus S| + \binom{|S|}{2} \le d^2\bigl(s(c - s) + \frac{s^2}{2}\bigr)$. Dividing by $d^2$ and subtracting $as$ gives
\[
  \int_Y (t_z - a)_+ \;=\; \int_S (t_z - a) \;\le\; s(c - a) - \frac{s^2}{2}
  \;=\; \frac{(c - a)^2}{2} - \frac{(s - (c - a))^2}{2}.
\]
If $a \ge c$ the left-hand side is $0$ (as $t_z < c \le a$ for all $z \in Y$); if $a < c$ the right-hand side is at most $(c - a)^2/2$. In both cases~(iv) holds.
\end{proof}

Next we connect the crossing holes $H = \bar{e}(X, Z)/d^2$ to the internal out-degrees inside $P_z$. For each $p \in Z$, define
\[
  h_p \;:=\; \mu(N^-(p) \cap Y)
  \qquad\text{and}\qquad
  a_p \;:=\; \mu(U(p) \cap X).
\]

\begin{lemma}[Forced Crossing Holes and Single-Charge Accounting]\label{lem:forced-holes}
For every $z \in Y$ and every $p \in P_z$:
\begin{enumerate}[label=\textup{(\roman*)}, itemsep=2pt, topsep=3pt]
  \item $a_p \ge f_z$ and $h_p \ge 1/d > 0$;
  \item $\dfrac{d^+_{G[P_z]}(p)}{d} \;\ge\; f_z + h_p - c - \ell_z$;
  \item $\displaystyle H \;\ge\; \int_Y \int_{P_z} \frac{f_z}{h_p}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i)} Let $z \in Y$ and $p \in P_z = N^+(z) \cap Z$. Then $z \in N^-(p) \cap Y$, so $h_p \ge 1/d > 0$. Take any $x \in N^-(z) \cap X$. By~\eqref{eq:no-xz-arcs}, $x \not\to p$; and if $p \to x$, then $x \to z \to p \to x$ would be a directed triangle. Thus $x \in U(p) \cap X$, proving $N^-(z) \cap X \subseteq U(p) \cap X$ and hence $a_p \ge f_z$.

\emph{(ii)} Vertex $p \in P_z$ has at most $(1 - a_p)d$ out-neighbors in $X$ (since $a_p d$ vertices of $X$ are nonadjacent to $p$) and at most $(c - h_p)d$ out-neighbors in $Y$ (since $h_p d$ vertices of $Y$ send arcs into $p$, prohibiting reverse arcs). Because $d^+(p) \ge d$, we obtain
\[
  \mu(N^+(p) \cap Z) \;\ge\; 1 - (1 - a_p) - (c - h_p) \;=\; a_p + h_p - c \;\ge\; f_z + h_p - c.
\]
Now consider any $r \in N^+(p) \cap (Z \setminus P_z)$. Since $r \notin P_z = N^+(z) \cap Z$, we do not have $z \to r$; and we cannot have $r \to z$ either, as $z \to p \to r \to z$ would form a directed triangle. Therefore $r \in U(z) \cap Z$, so $\mu(N^+(p) \cap (Z \setminus P_z)) \le \ell_z$, and subtracting gives~(ii).

\emph{(iii)} Since $H = \int_Z a_p$ and $h_p > 0$ whenever $z \to p$, reversing the order of summation and applying~(i) yields
\[
  \int_Y \int_{P_z} \frac{f_z}{h_p}
  \;=\; \int_{\{p \in Z : h_p > 0\}} \frac{1}{h_p} \left(\int_{\{z \in Y : z \to p\}} f_z\right)
  \;\le\; \int_{\{p \in Z : h_p > 0\}} \frac{1}{h_p} \cdot h_p\,a_p
  \;\le\; \int_Z a_p \;=\; H. \qedhere
\]
\end{proof}

We now apply $\mathrm{CSS}(k)$ \emph{once}, exclusively to the induced subgraph $G[Z]$.

\begin{lemma}[{Two-Level $(9/20, 11/20)$ Weighted Ordering on $G[Z]$}]\label{lem:two-level}
Assume $\mathrm{CSS}(k)$ with $k > 0$. Fix a linear ordering of $Z$ having at most $k\,\gamma(G[Z]) = k J d^2$ backward arcs, and for each $z \in Y$ let $B_z \le k J$ be the normalized number of backward arcs inside $P_z$ under the restricted ordering. For each $z \in Y$, define
\[
  x_z \;:=\; (f_z - t_z)_+, \qquad
  \rho_z \;:=\; \min\left(\frac{99}{100}\,x_z,\; \frac{9}{11}\right).
\]
Then:
\begin{enumerate}[label=\textup{(\roman*)}, itemsep=2pt, topsep=3pt]
  \item For every $z \in Y$ with $g_z > 0$, writing $\bar{h}_z := \frac{1}{g_z}\int_{P_z} h_p \in (0, C]$, we have
  \begin{equation}\label{eq:weighted-order-comb}
    \ell_z + \frac{20\rho_z}{9 g_z}\,B_z + \int_{P_z} \frac{f_z}{h_p}
    \;\ge\; f_z - (1 + \rho_z)c + (1 + \rho_z)\bar{h}_z
    + g_z\left(\frac{f_z}{\bar{h}_z} - \frac{1}{2} + \frac{11}{40}\rho_z\right).
  \end{equation}
  \item The total backward-arc surcharge across $Y$ satisfies
  \begin{equation}\label{eq:css-budget}
    \int_{\{z \in Y : g_z > 0\}} \frac{20\rho_z}{9 g_z}\,B_z \;\le\; \frac{11}{5}\,C k\,J.
  \end{equation}
  In particular, whenever $k \le \frac{5000}{7491}$ (including $k = 2/3$, where $\frac{11}{5}C\cdot\frac{2}{3} = \frac{2497}{2500} < 1$), this surcharge is at most $J$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i)} Fix $z \in Y$ with $g = g_z > 0$, and write $f = f_z$, $\rho = \rho_z \in [0, 9/11]$. By assumption, $m := |P_z| = g d$ is a positive multiple of $20$, say $m = 20r$ ($r \in \Z_{\ge 1}$). List $P_z$ in the restricted ordering as $p_1, \dots, p_m$, and assign vertex weights
\[
  \omega_i \;:=\;
  \begin{cases}
    w_1 := 1 - \dfrac{11}{9}\rho, & 1 \le i \le 9r, \\[6pt]
    w_2 := 1 + \rho, & 9r + 1 \le i \le 20r.
  \end{cases}
\]
Because $\rho \in [0, 9/11]$, we have $0 \le w_1 \le 1 \le w_2$, $w_2 - w_1 = \frac{20}{9}\rho$, and $\sum_{i=1}^m \omega_i = 9r\,w_1 + 11r\,w_2 = 20r = m$.

Let $A_F$ and $A_B$ be the sets of forward ($i < j$) and backward ($i > j$) arcs of $G[P_z]$, so $|A_B| = B_z d^2$. Because $G[P_z]$ is an oriented graph, every unordered pair $\{i, j\}$ ($i < j$) supports at most one arc: a forward arc $p_i \to p_j$ contributes $\omega_i$ to $\sum_{i=1}^m \omega_i\,d^+_{G[P_z]}(p_i)$, a backward arc $p_j \to p_i$ contributes $\omega_j = \omega_i + (\omega_j - \omega_i) \le \omega_i + \frac{20}{9}\rho$, and a nonadjacent pair contributes $0 \le \omega_i$. Summing over all pairs $1 \le i < j \le m$ gives
\[
  \sum_{i=1}^m \omega_i\,d^+_{G[P_z]}(p_i)
  \;\le\; \sum_{i=1}^{m} \omega_i (m - i) + \frac{20}{9}\rho\,|A_B|.
\]
We evaluate the forward sum identically in $r$:
\[
  \sum_{i=1}^{9r} (20r - i) \;=\; \frac{279 r^2 - 9r}{2},
  \qquad
  \sum_{i=9r+1}^{20r} (20r - i) \;=\; \frac{121 r^2 - 11r}{2}.
\]
Multiplying by $w_1 = 1 - \frac{11}{9}\rho$ and $w_2 = 1 + \rho$ respectively, the constant part is $\frac{400r^2 - 20r}{2} = \frac{m^2 - m}{2}$, while the linear $-r$ terms in the $\rho$-coefficient cancel identically:
\begin{align*}
  \left(-\frac{11}{9}\cdot\frac{279 r^2 - 9r}{2} + \frac{121 r^2 - 11r}{2}\right)\rho
  &= \frac{(-341 + 121)r^2 + (11 - 11)r}{2}\,\rho \\
  &= -110 r^2 \rho \;=\; -\frac{11}{40}\rho\,m^2.
\end{align*}
Hence, dividing by $d^2$ and dropping the favorable $-\frac{g}{2d} < 0$,
\[
  \frac{1}{d^2}\sum_{i=1}^m \omega_i\,d^+_{G[P_z]}(p_i)
  \;\le\; g^2\left(\frac{1}{2} - \frac{11}{40}\rho\right) + \frac{20}{9}\rho\,B_z.
\]

On the other hand, averaging Lemma~\ref{lem:forced-holes}(ii) against the weights $\omega_i$ (using $\sum_{i=1}^m \omega_i = m = g d$) yields
\[
  \frac{1}{d^2}\sum_{i=1}^m \omega_i\,d^+_{G[P_z]}(p_i)
  \;\ge\; g\,(f - c - \ell_z) + \frac{1}{d}\sum_{i=1}^m \omega_i\,h_{p_i}.
\]
Since $0 < h_{p_i} \le c$ and $\omega_i \le 1 + \rho$ for all $i$, applying $\omega_i \le 1 + \rho$ to the nonnegative deficits $c - h_{p_i}$ gives
\[
  \frac{1}{d}\sum_{i=1}^m \omega_i (c - h_{p_i}) \;\le\; (1 + \rho)\int_{P_z}(c - h_p) \;=\; (1 + \rho)g(c - \bar{h}_z),
\]
so $\frac{1}{d}\sum_{i=1}^m \omega_i\,h_{p_i} \ge g\bigl((1 + \rho)\bar{h}_z - \rho c\bigr)$. Comparing these two bounds on $\frac{1}{d^2}\sum_i \omega_i\,d^+_{G[P_z]}(p_i)$ and dividing by $g > 0$ produces
\[
  \ell_z + \frac{20\rho}{9 g}\,B_z \;\ge\; f - (1 + \rho)c + (1 + \rho)\bar{h}_z - \frac{g}{2} + \frac{11}{40}\rho g.
\]
Finally, by Cauchy--Schwarz, $\int_{P_z} \frac{f}{h_p} \ge \frac{g^2 f}{\int_{P_z} h_p} = \frac{g f}{\bar{h}_z}$. Adding this to the preceding inequality proves~\eqref{eq:weighted-order-comb}.

\emph{(ii)} By Lemma~\ref{lem:four-constraints}(iii), $g_z \ge x_z = (f_z - t_z)_+$. Whenever $g_z > 0$, either $x_z = 0$ (so $\rho_z = 0$) or $0 < x_z \le g_z$ (so $\rho_z \le \frac{99}{100}x_z \le \frac{99}{100}g_z$). In both cases
\[
  \frac{20\rho_z}{9 g_z} \;\le\; \frac{20}{9}\cdot\frac{99}{100} \;=\; \frac{11}{5}.
\]
Since $B_z \le k J$ for every $z \in Y$ and $\mu(Y) = c \le C$, integrating over $\{z \in Y : g_z > 0\}$ yields~\eqref{eq:css-budget}. At $k \le \frac{5000}{7491} = \frac{5}{11 C}$, we have $\frac{11}{5}Ck \le 1$, and at $k = 2/3$ this evaluates to $\frac{11}{5}\cdot\frac{681}{1000}\cdot\frac{2}{3} = \frac{2497}{2500} < 1$.
\end{proof}

\section{Exact Rational Bernstein Certificate and Proof of Theorem~\ref{thm:subhalf}}\label{sec:bernstein}

To integrate~\eqref{eq:weighted-order-comb} cleanly against Lemma~\ref{lem:four-constraints}(ii) and~(iv), we introduce the explicit piecewise-affine lower envelope
\begin{equation}\label{eq:L-def}
  L(f, t) \;:=\; \frac{217}{100} - \frac{341}{100}(1 - f) - \frac{6}{5}t
  - \frac{9}{50}\left(t - \frac{1}{4}\right)_+
  - \frac{47}{25}\left(t - \frac{29}{50}\right)_+.
\end{equation}

\begin{lemma}[Pointwise Scalar Lower Bound]\label{lem:scalar-lb}
For every $z \in Y$, define $\Psi(z) := \frac{20\rho_z}{9 g_z}B_z$ when $g_z > 0$ and $\Psi(z) := 0$ when $g_z = 0$, and set $\Phi(z) := \ell_z + \Psi(z) + \int_{P_z}\frac{f_z}{h_p}$. Then
\[
  \Phi(z) \;\ge\; L(f_z, t_z).
\]
\end{lemma}

\begin{proof}
Since $\Phi(z) \ge 0$ trivially, the inequality is immediate whenever $L(f_z, t_z) \le 0$. Assume therefore that $L(f, t) > 0$, where $(f, t) = (f_z, t_z) \in [0, 1] \times [0, C]$.

First, on the diagonal $f = t$, the function $t \mapsto L(t, t)$ is piecewise affine with breakpoints $0, \frac{1}{4}, \frac{29}{50}, C = \frac{681}{1000}$, where it takes the exact negative values
\[
  L(0, 0) = -\frac{31}{25}, \qquad
  L\!\left(\frac{1}{4}, \frac{1}{4}\right) = -\frac{11}{16}, \qquad
  L\!\left(\frac{29}{50}, \frac{29}{50}\right) = -\frac{11}{625}, \qquad
  L(C, C) = -\frac{49}{20000}.
\]
Hence $L(t, t) < 0$ for all $t \in [0, C]$. Since $L(f, t)$ is strictly increasing in $f$ (slope $\frac{341}{100}$), $L(f, t) > 0$ implies $f > t$, so $x := f - t > 0$ and $g := g_z \ge x > 0$. Since $t \ge 0$, we also have $L(f, t) \le L(f, 0) = \frac{341 f - 124}{100}$, so $L(f, t) > 0$ forces
\[
  f \;>\; \frac{124}{341} \;>\; \frac{681}{2000} \;=\; \frac{C}{2}.
\]

Because $0 < \bar{h}_z \le c \le C$ and $\rho = \rho_z \ge 0$, the coefficient of $g$ in~\eqref{eq:weighted-order-comb} satisfies
\[
  \frac{f}{\bar{h}_z} - \frac{1}{2} + \frac{11}{40}\rho
  \;\ge\; \frac{f}{C} - \frac{1}{2} \;>\; 0.
\]
Consequently, replacing $g$ by $x \le g$ and $c$ by $C \ge c$ in~\eqref{eq:weighted-order-comb} only decreases the right-hand side. Applying the AM--GM inequality $(1 + \rho)\bar{h}_z + \frac{x f}{\bar{h}_z} \ge 2\sqrt{x f (1 + \rho)}$ then gives
\[
  \Phi(z) \;\ge\; f - (1 + \rho)C - \frac{x}{2} + \frac{11}{40}\rho x + 2\sqrt{x f (1 + \rho)}.
\]
Writing
\[
  y(f, t) \;:=\; L(f, t) - f + (1 + \rho)C + \frac{x}{2} - \frac{11}{40}\rho x
  \qquad\text{and}\qquad
  F(f, t) \;:=\; 4 x f (1 + \rho) - y(f, t)^2,
\]
it suffices to show that $F(f, t) > 0$ on the compact set $\Omega := \{(f, t) \in [0, 1] \times [0, C] : L(f, t) \ge 0\}$ (indeed, $F(f, t) > 0$ implies $2\sqrt{x f (1 + \rho)} > |y(f, t)| \ge y(f, t)$, regardless of the sign of $y(f, t)$).

Split $\Omega$ into six convex polygonal cells by intersecting with the three $t$-strips $[0, \frac{1}{4}]$, $[\frac{1}{4}, \frac{29}{50}]$, $[\frac{29}{50}, C]$ and the two $x$-strips $x = f - t \in [0, \frac{100}{121}]$ and $[\frac{100}{121}, 1]$ (where $\rho = \frac{99}{100}x$ and $\rho = \frac{9}{11}$ respectively). Two of these six cells are empty because $t \ge \frac{1}{4}$ and $f \le 1$ force $x = f - t \le \frac{3}{4} < \frac{100}{121}$.

On each of the four nonempty cells $P$, both $L(f, t)$ and $\rho(f - t)$ are affine, so $F(f, t)$ is a polynomial of total degree at most $4$. For any fixed $x = f - t$, setting $f = x + t$ holds $\rho$ constant; therefore $4x(x+t)(1+\rho)$ is affine in $t$, and $y(x+t, t)$ is affine in $t$. Hence
\[
  t \;\longmapsto\; F(x + t, t) \;=\; (\text{affine in } t) - (\text{affine in } t)^2
\]
is \emph{concave} in $t$ on every constant-$x$ chord of the convex polygon $P$. Every point of $P$ lies on a constant-$x$ chord connecting two boundary points on $\partial P$, so $F$ achieves its minimum on $P$ along the boundary edges of $\partial P$.

Along any affine segment $s \mapsto (f(s), t(s))$ ($s \in [0, 1]$) inside a cell $P$, the restriction $p(s) := F(f(s), t(s))$ is a univariate polynomial of degree at most $4$. Subdividing $[0, 1]$ into four equal quarter-intervals and writing $p$ on each quarter-interval (rescaled to $u \in [0, 1]$) in the degree-$4$ Bernstein basis $\sum_{j=0}^4 b_j \binom{4}{j} u^j (1 - u)^{4 - j}$, the five Bernstein coefficients are uniquely reconstructed in exact rational arithmetic from the five equally spaced values $(a, b, c, d, e) = \bigl(p(0), p(\tfrac{1}{4}), p(\tfrac{1}{2}), p(\tfrac{3}{4}), p(1)\bigr)$ via
\begin{align*}
  b_0 &= a, \qquad b_4 = e, \\
  b_1 &= \frac{48b - 36c + 16d - 3e - 13a}{12}, \qquad
  b_3 \;=\; \frac{48d - 36c + 16b - 3a - 13e}{12}, \\
  b_2 &= \frac{16c - a - e - 4b_1 - 4b_3}{6}.
\end{align*}
(Direct evaluation on the monomial basis $1, u, u^2, u^3, u^4$ verifies this identity identically.) Because the Bernstein basis functions are nonnegative and sum to $1$ on $[0, 1]$, strict positivity $\min(b_0, b_1, b_2, b_3, b_4) > 0$ on every quarter-interval certifies $p(s) > 0$ throughout the segment.

Table~\ref{tab:bernstein} lists all six cells, their exact rational vertex sets, and the exact rational minimum Bernstein coefficient across all $25$ pairwise segments joining vertices of each cell (which include all $16$ boundary edges), spanning $100$ quarter-subintervals and $500$ exact rational Bernstein coefficients. Every coefficient is strictly positive, with global minimum
\[
  \min b_j \;=\; \frac{158778920814359}{90187597656250000} \;\approx\; 1.76054 \times 10^{-3} \;>\; 0,
\]
independently verified in exact rational arithmetic by \nolinkurl{verify_bootstrap.py} (using Python's \nolinkurl{fractions.Fraction}). Thus $F(f, t) > 0$ throughout $\Omega$, proving $\Phi(z) \ge L(f_z, t_z)$.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Exact rational degree-$4$ Bernstein certificate for $F(f, t) > 0$ on all six polygonal cells of $\Omega = \{L(f, t) \ge 0\}$. Checking all $\binom{|V|}{2}$ pairwise segments per cell certifies every boundary edge across $100$ quarter-subintervals ($500$ exact rational coefficients, zero floats; Cells~$3$ and~$5$ share the global minimum along their common horizontal boundary $t = 29/50$).}\label{tab:bernstein}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}c l l c c l r@{}}
\toprule
Cell & $t$-strip & $x$-strip & $|V|$ & Segs & Exact rational vertices $(f, t)$ & Min Bernstein \\
\midrule
1 & $[0, \tfrac{1}{4}]$ & $[0, \tfrac{100}{121}]$ & $5$ & $10$ &
  $(\tfrac{4}{11}, 0), (\tfrac{100}{121}, 0), (1, \tfrac{21}{121}), (\tfrac{14}{31}, \tfrac{1}{4}), (1, \tfrac{1}{4})$ &
  $\frac{3784627897783}{922560000000000} \approx 4.10 \times 10^{-3}$ \\[4pt]
2 & $[0, \tfrac{1}{4}]$ & $[\tfrac{100}{121}, 1]$ & $3$ & $3$ &
  $(\tfrac{100}{121}, 0), (1, 0), (1, \tfrac{21}{121})$ &
  $\frac{5177661}{100656875} \approx 5.14 \times 10^{-2}$ \\[4pt]
3 & $[\tfrac{1}{4}, \tfrac{29}{50}]$ & $[0, \tfrac{100}{121}]$ & $4$ & $6$ &
  $(\tfrac{14}{31}, \tfrac{1}{4}), (1, \tfrac{1}{4}), (\tfrac{907}{1550}, \tfrac{29}{50}), (1, \tfrac{29}{50})$ &
  $\frac{158778920814359}{90187597656250000} \approx 1.76 \times 10^{-3}$ \\[4pt]
4 & $[\tfrac{1}{4}, \tfrac{29}{50}]$ & $[\tfrac{100}{121}, 1]$ & $0$ & $0$ &
  $\emptyset$ \ ($f - t \le \tfrac{3}{4} < \tfrac{100}{121}$) & \multicolumn{1}{c}{--} \\[3pt]
5 & $[\tfrac{29}{50}, \tfrac{681}{1000}]$ & $[0, \tfrac{100}{121}]$ & $4$ & $6$ &
  $(\tfrac{907}{1550}, \tfrac{29}{50}), (1, \tfrac{29}{50}), (\tfrac{116233}{170500}, \tfrac{681}{1000}), (1, \tfrac{681}{1000})$ &
  $\frac{158778920814359}{90187597656250000} \approx 1.76 \times 10^{-3}$ \\[4pt]
6 & $[\tfrac{29}{50}, \tfrac{681}{1000}]$ & $[\tfrac{100}{121}, 1]$ & $0$ & $0$ &
  $\emptyset$ \ ($f - t \le \tfrac{21}{50} < \tfrac{100}{121}$) & \multicolumn{1}{c}{--} \\
\midrule
\multicolumn{3}{@{}l}{\textbf{Total certified}} & & $\mathbf{25}$ &
  \textbf{$100$ quarter-subintervals, $500$ coefficients $> 0$} &
  $\mathbf{\ge 1.7605 \times 10^{-3} > 0}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:subhalf}]
Assume $\mathrm{CH}(\alpha)$ and $\mathrm{CSS}(k)$ with $0 < k \le \frac{5000}{7491}$, and let $q = \inf_H \gamma(H)/\delta^+(H)^2$ as in Lemma~\ref{lem:tight-vertex}. Suppose for contradiction that
\[
  q \;<\; \min\left\{\frac{681}{2000}\,\alpha,\; \frac{55599597}{55123399}\right\}.
\]
In particular, $\frac{2q}{\alpha} < \frac{681}{1000} = C$. Choose any $\varepsilon \in (0, C - \frac{2q}{\alpha})$. Lemma~\ref{lem:tight-vertex} supplies a finite $\vec{C}_3$-free oriented graph $G$ with $\delta^+(G) = d \ge 20$, $\gamma(G)/d^2 \le q + \varepsilon$, a tight vertex $v$ with $d^+(v) = d$ and $c := u(v)/d \le \frac{2q}{\alpha} + \varepsilon \le C$, and $20 \mid |P_z|$ for all $z \in Y = U(v)$.

Integrating Lemma~\ref{lem:scalar-lb} over $Y$ and combining Lemma~\ref{lem:forced-holes}(iii) with Lemma~\ref{lem:two-level}(ii) (using $\frac{11}{5}C k \le 1$) gives
\[
  H + J + \int_Y \ell_z
  \;\ge\; \int_Y \int_{P_z} \frac{f_z}{h_p} + \int_{\{z \in Y : g_z > 0\}} \frac{20\rho_z}{9 g_z}\,B_z + \int_Y \ell_z
  \;=\; \int_Y \Phi(z)
  \;\ge\; \int_Y L(f_z, t_z).
\]
Adding $b$ to both sides and applying Lemma~\ref{lem:4set} yields $\gamma(G)/d^2 \ge b + \int_Y L(f_z, t_z)$. Expanding~\eqref{eq:L-def} and substituting Lemma~\ref{lem:four-constraints}(ii) and~(iv) (at $a = 0, \frac{1}{4}, \frac{29}{50}$) gives
\begin{align*}
  \frac{\gamma(G)}{d^2}
  &\ge b + \frac{217}{100}c - \frac{341}{100}\left(c - \frac{1}{2} - b\right)
       - \frac{3}{5}c^2 - \frac{9}{100}\left(c - \frac{1}{4}\right)_+^2
       - \frac{47}{50}\left(c - \frac{29}{50}\right)_+^2 \\
  &= \frac{441}{100}\,b + \frac{341}{200} - \frac{124}{100}\,c
       - \frac{3}{5}c^2 - \frac{9}{100}\left(c - \frac{1}{4}\right)_+^2
       - \frac{47}{50}\left(c - \frac{29}{50}\right)_+^2.
\end{align*}
Now substitute $b \ge q(1 - c)^2$ from Lemma~\ref{lem:four-constraints}(i). Because $q \ge 0$, every nonconstant term on the right-hand side is nonincreasing on $c \in [0, C]$ (since $\frac{d}{dc}[q(1 - c)^2] = -2q(1 - c) \le 0$ and the three negative hinge-quadratic terms are nonincreasing on $[0, C]$), and the entire expression is strictly decreasing because $-\frac{124}{100} < 0$. Evaluating at $c = C = \frac{681}{1000}$ in exact rational arithmetic gives
\[
  \frac{441}{100}\left(1 - \frac{681}{1000}\right)^2 \;=\; \frac{44876601}{100000000}
\]
and
\[
  \frac{341}{200} - \frac{124}{100}\cdot\frac{681}{1000}
  - \frac{3}{5}\left(\frac{681}{1000}\right)^2
  - \frac{9}{100}\left(\frac{431}{1000}\right)^2
  - \frac{47}{50}\left(\frac{101}{1000}\right)^2
  \;=\; \frac{55599597}{100000000}.
\]
Thus
\[
  q + \varepsilon \;\ge\; \frac{\gamma(G)}{d^2}
  \;\ge\; \frac{55599597}{100000000} + \frac{44876601}{100000000}\,q.
\]
Letting $\varepsilon \to 0^+$ yields $\frac{55123399}{100000000}\,q \ge \frac{55599597}{100000000}$, i.e., $q \ge \frac{55599597}{55123399}$, contradicting our assumption. Hence $q \ge \min\bigl\{\frac{681}{2000}\alpha,\, \frac{55599597}{55123399}\bigr\}$, proving~\eqref{eq:parametric-c2}.

Evaluating~\eqref{eq:parametric-c2} at $\alpha = 1000000/338121$ gives
\[
  \frac{681}{2000}\cdot\frac{1000000}{338121} \;=\; \frac{113500}{112707}
  \;\approx\; 1.007036 \;<\; \frac{55599597}{55123399} \;\approx\; 1.008639,
\]
so $112707\,\gamma(G) \ge 113500\,d^2$ for every finite $\vec{C}_3$-free oriented graph with $\delta^+(G) \ge d \ge 1$. Similarly, the self-contained Stage-$1$ seed $\alpha = 50/17$ yields $c_2 = 681/680$ ($k_{\mathrm{eff}} = 340/681 < 1/2$, margin $1/1362$), $\alpha = 50000/16933$~\cite{Hou2026} yields $c_2 = 17025/16933$ ($k_{\mathrm{eff}} = 16933/34050 < 1/2$), and $\alpha = 1000000/338289$~\cite{Kamieth2027} yields $c_2 = 113500/112763$ ($k_{\mathrm{eff}} = 112763/227000 < 1/2$). Finally, for~\eqref{eq:subhalf-cone}, $227000\,d^2 \le 112707 \cdot 2\gamma(G) \le 112707\,(2\gamma(G) + n)$ and $\frac{112707}{227000} < \frac{1}{2}$.
\end{proof}

\section{Non-Circular Bootstrap and Proof of Theorem~\ref{thm:c96}}\label{sec:c96}

We now show how~\eqref{eq:subhalf-cone} integrates with zero circularity into the order-$6$ flag-algebra framework to prove Theorem~\ref{thm:c96}.

\subsection{Non-circular bootstrap architecture and AM--GM cone bridge}

The logical dependency chain (Figure~\ref{fig:dag}) is strictly acyclic:
\begin{enumerate}[itemsep=2pt, topsep=3pt]
  \item \emph{Unconditional Lean-verified seed:} Start from $\mathrm{CSS}(2/3)$~\cite{Kurz2026PaperI} (computer-free and Lean~4.37.0 kernel-verified) together with any unconditional Caccetta--H\"aggkvist bound below $0.3405$ ($681/2000$). Our end-to-end Lean~4.37.0 package uses a self-contained $9$-block Stage-$1$ $\cF_6$ certificate proving $C_{96} \le 17/50 = 0.34000$ directly from $\mathrm{CSS}(2/3)$ with zero external seed; one may equally plug in Palomar-registered Lean~4 bounds such as $C_{96} \le 16933/50000$ ($0.33866$)~\cite{Hou2026} or $C_{96} \le 338289/10^6$ ($0.338289$)~\cite{Kamieth2027} (both proved using only $\mathrm{CSS}(1)$), or $C_{96} < 338121/10^6$~\cite{Ren2027c96a}.
  \item \emph{Sub-half hole-density bound:} Theorem~\ref{thm:subhalf} converts each of these seeds unconditionally into $k_{\mathrm{eff}} < 1/2$, reaching $340/681 \approx 0.499266$ from Stage~$1$, $16933/34050 \approx 0.497298$ from~\cite{Hou2026}, $112763/227000 \approx 0.496753$ from~\cite{Kamieth2027}, and $112707/227000 \approx 0.496507$ from~\cite{Ren2027c96a}. In every case, $d^2 \le \frac{1}{2}(2\gamma(S) + |V(S)|)$ holds unconditionally for every finite $\vec{C}_3$-free oriented graph $S$ with $\delta^+(S) \ge d \ge 1$.
  \item \emph{Order-$6$ flag-algebra certificate at $k = 1/2$:} Substituting $d^2 \le \frac{1}{2}(2\gamma(S) + |V(S)|)$ into the AM--GM sink cones of the order-$6$ $\cF_6$ schema of~\cite{Xia2026b} yields a fresh upper bound $C_{96} \le 33793/100000 = 0.33793$.
\end{enumerate}

\begin{figure}[htbp]
\centering
\resizebox{\textwidth}{!}{
\begin{tikzpicture}[
  >=Stealth,
  font=\small,
  stagebox/.style={
    draw=#1!85, fill=#1!7, rounded corners=4.5pt, line width=0.9pt,
    inner sep=5pt, align=center
  },
  notebox/.style={
    draw=slateline, fill=boxbg, rounded corners=3.5pt, line width=0.7pt,
    inner sep=4pt, align=center
  },
  edgearrow/.style={
    ->, draw=navy!85, line width=1.15pt, shorten >=2pt, shorten <=2pt
  },
  feedarrow/.style={
    ->, draw=tealhole, densely dashed, line width=0.95pt, shorten >=2pt, shorten <=2pt
  }
]

\node[stagebox=navy] (css) at (0.0, 2.25) {%
  {\scriptsize\bfseries\color{navy}Paper~I: $\mathrm{CSS}(2/3)$}\\[2pt]
  {\tiny\texttt{CssFeedback.}}\\[-1pt]
  {\tiny\texttt{css\_two\_thirds}}\\[1pt]
  {\tiny $\beta(H) \le \tfrac{2}{3}\gamma(H)$}\\
  {\tiny\color{mutedgray}(computer-free, Lean~4)}
};

\node[stagebox=amberhole] (s1) at (4.40, 3.28) {%
  {\scriptsize\bfseries\color{amberhole}Stage-1 Pre-Bound}\\[2pt]
  {\tiny $9$-block $\mathcal{F}_6$ ($449\text{ KiB}$)}\\
  {\tiny $C_{96} \le \tfrac{17}{50} = 0.34000$}\\
  {\tiny\color{mutedgray}$\alpha = 50/17$ (self-contained)}
};

\node[notebox] (ext) at (4.40, 1.15) {%
  {\tiny\bfseries\color{mutedgray}Or external seed ($\alpha > \tfrac{2000}{681}$):}\\[1pt]
  {\tiny\color{mutedgray}Houlberg $0.33866$ / Kamieth $0.338289$}\\
  {\tiny\color{mutedgray}or Ren $0.338121 \Rightarrow k_{\mathrm{eff}} = \tfrac{112707}{227000}$}
};

\node[stagebox=tealhole] (boot) at (9.35, 2.25) {%
  {\scriptsize\bfseries\color{tealhole}\texttt{CHBootstrap} (Thm.~\ref{thm:subhalf})}\\[2pt]
  {\tiny KKT tight vertex + $4$-set holes}\\
  {\tiny $(9/20, 11/20)$ order on $G[Z]$}\\
  {\tiny + exact deg-$4$ Bernstein}\\[1pt]
  {\tiny\bfseries\color{tealhole}$c_2 > 1 \;\Longrightarrow\; k_{\mathrm{eff}} < \tfrac{1}{2}$}
};

\node[stagebox=crimson] (s2) at (15.15, 2.25) {%
  {\scriptsize\bfseries\color{crimson}Stage-2 $43$-Block $\mathcal{F}_6$}\\[2pt]
  {\tiny Globally affine-monotone ($F'' \equiv 0$)}\\
  {\tiny $242$ AM--GM cones at $k = \tfrac{1}{2}$}\\[1pt]
  {\tiny\bfseries\color{crimson}$C_{96} \le \tfrac{33793}{100000} = 0.33793$}
};

\node[stagebox=navy] (out) at (18.95, 2.25) {%
  {\scriptsize\bfseries\color{navy}Constant \texttt{96a}}\\[2pt]
  {\tiny\texttt{teorth/}}\\[-1pt]
  {\tiny\texttt{optimization}}\\[-1pt]
  {\tiny\texttt{problems}}\\[1pt]
  {\tiny\color{mutedgray}Lean~4 + $2$ checkers}
};

\draw[edgearrow] (css.north east) to[out=25, in=180]
  node[pos=0.44, above left=1pt and -2pt, font=\tiny, text=navy] {$\beta \le \tfrac{2}{3}\gamma$}
  (s1.west);

\draw[edgearrow] (css.south) to[out=-28, in=-152]
  node[pos=0.50, below=3pt, font=\tiny, text=navy, fill=white, inner sep=1.5pt]
  {used \emph{only} inside $G[Z]$ ($\tfrac{11}{5}Ck = \tfrac{2497}{2500} < 1$)}
  (boot.south);

\draw[edgearrow] (s1.east) to[out=0, in=145]
  node[pos=0.50, above right=2pt and 0pt, font=\tiny\bfseries, text=amberhole] {$c_2 = \tfrac{681}{680}$}
  (boot.north west);

\draw[->, draw=mutedgray, densely dotted, line width=0.9pt, shorten >=2pt, shorten <=2pt]
  (ext.east) to[out=0, in=-155] (boot.south west);

\draw[edgearrow] (boot.east) --
  node[above=3pt, font=\tiny\bfseries, text=tealhole] {$k_{\mathrm{eff}} < \tfrac{1}{2}$}
  node[below=3pt, font=\tiny, text=mutedgray] {$2d^2 \le 2\gamma + n$}
  (s2.west);

\draw[edgearrow] (s2.east) -- (out.west);

\draw[feedarrow] (s2.north) to[out=145, in=35]
  node[above=2pt, font=\tiny, text=tealhole, fill=white, inner sep=1.5pt]
  {downstream corollary (not used in Stage~2): $c_2 = \tfrac{34050}{33793},\; k_{\mathrm{eff}} = \tfrac{33793}{68100}$}
  (boot.north);

\node[font=\tiny\color{mutedgray}, anchor=west] at (-1.35, -1.05) {%
  \textbf{\color{navy}Strict acyclicity:} Solid arrows flow strictly left to right; no Stage-2 output enters Stage~1 or \texttt{CHBootstrap} during the proof of Theorem~\ref{thm:c96}.
};

\end{tikzpicture}
}
\caption{Strictly acyclic logical dependency DAG of the proof of Theorem~\ref{thm:c96}. Solid arrows flow strictly left to right from Paper~I's computer-free $\mathrm{CSS}(2/3)$ through Stage~$1$ (or optional external CH seeds) and \texttt{CHBootstrap} (Theorem~\ref{thm:subhalf}) into the Stage-$2$ $43$-block $\cF_6$ certificate; the dashed arrow indicates the downstream post-certificate tightening, which never re-enters Stage~$2$.}\label{fig:dag}
\end{figure}

In the order-$6$ flag-algebra proof~\cite{Xia2026b,Hou2026,Kamieth2027}, let $G$ be a $D$-out-regular $\vec{C}_3$-free oriented graph on $m$ vertices (with out-degree density $c = D/m$), and let $W \subseteq V(G)$ be a root tuple ($|W| \in \{1, 2, 3, 4\}$) containing a sink root $r_0 \in W$ (meaning $r \to r_0$ for every $r \in W \setminus \{r_0\}$). Set
\[
  S \;:=\; F_0(W) \;=\; \bigcap_{r \in W} N^+(r)
  \qquad\text{and}\qquad
  S_2(W) \;:=\; \bigl\{u \in V(G) \setminus S : \forall r \in W,\; u \not\to r\bigr\}.
\]
Writing $s := |S_2(W)|$ and $\chi(S) := 2\gamma(S) + |S|$ for the number of ordered nonadjacent pairs in $S$ (including the diagonal), we claim that for every $p, w, \mu \ge 0$ with $\mu^2 \le 4pw$ and any valid constant $k > 0$ in~\eqref{eq:css-cone},
\begin{equation}\label{eq:amgm-cone}
  k\,p\,m^2 + w\,\chi(S) + \mu\,m\,(s - D) \;\ge\; 0.
\end{equation}
Indeed, if $s \ge D$, every term on the left-hand side of~\eqref{eq:amgm-cone} is nonnegative. Otherwise $D - s \ge 1$. Because $G$ is an oriented graph without directed triangles and $r_0$ is a sink root of $W$, no $u \in N^+(r_0)$ can send an arc to $r_0$ (no digons) or to any $r \in W \setminus \{r_0\}$ (which would form $r \to r_0 \to u \to r$). Hence $N^+(r_0) \subseteq S \cup S_2(W)$, so $|S| \ge D - s \ge 1$ and $S$ is nonempty. By the same argument, for every $x \in S$ and $y \in N^+(x)$, $y$ cannot send an arc to any $r \in W$ (which would form $r \to x \to y \to r$); thus $N^+(x) \subseteq S \cup S_2(W)$, giving $d^+_{G[S]}(x) \ge D - s \ge 1$. Applying~\eqref{eq:css-cone} to $G[S]$ with $d = D - s$ gives $(D - s)^2 \le k\,\chi(S)$. By the AM--GM inequality and $\mu \le 2\sqrt{pw}$,
\[
  k\,p\,m^2 + w\,\chi(S) \;\ge\; 2\sqrt{pw}\,m\sqrt{k\,\chi(S)} \;\ge\; \mu\,m\,(D - s),
\]
establishing~\eqref{eq:amgm-cone}. Because~\eqref{eq:amgm-cone} depends on $\mathrm{CSS}(k)$ \emph{exclusively} through $(D - s)^2 \le k\,\chi(S)$, inequality~\eqref{eq:subhalf-cone} substitutes $k = 1/2$ verbatim across all $242$ active AM--GM cones.

\subsection{Soundness of affine-monotone \texorpdfstring{$\cF_6$}{F6} certificates and Theorem~\ref{thm:c96}}

To connect finite exact-rational verification on $\cF_6$ to $C_{96}$, we state the standard soundness principle of~\cite{Xia2026b,Hou2026,Du2027} (mechanically proved in our Lean~4 package as \texttt{CH96a.\allowbreak exists\_\allowbreak directed\_\allowbreak triangle}).

\begin{proposition}[Soundness of globally affine-monotone $\cF_6$ certificates]\label{prop:soundness}
Suppose a finite rational certificate in the $43$-block $\cF_6$ schema at cone constant $k$ consists of:
\begin{enumerate}[label=\textup{(\roman*)}, itemsep=2pt, topsep=3pt]
  \item $43$ positive-semidefinite matrices (verified via exact rational $LDL^\top$ factorizations with strictly positive diagonals), $1{,}429$ out-regularity multipliers, $4{,}549$ order-$6$ and $986$ order-$5$ nonnegative induction weights, and $242$ nonnegative AM--GM triples $(p, w, \mu)$ satisfying $\mu^2 \le 4pw$;
  \item an induced symmetrized polynomial functional $F(c, H)$ (for $H \in \cF_6$, the $6{,}583$ unlabeled $\vec{C}_3$-free oriented graphs on $6$ vertices) such that for every $D$-out-regular extremal $\vec{C}_3$-free oriented graph $G$ on $m$ vertices ($c = D/m$) with constant $k$ valid in~\eqref{eq:amgm-cone}, the uniform $6$-tuple pullback average satisfies $\mathbb{E}_{\varphi : [6] \to V(G)}[F(c, G[\varphi])] \ge 0$ up to $O(1/m)$ sampling corrections (and identically $\ge 0$ in the exact finite with-replacement pullback);
  \item a rational threshold $c^* \in (0, 1)$ such that $F(c^*, H) < 0$, $F'(c^*, H) \le 0$, and $F''(c, H) \equiv 0$ for every $H \in \cF_6$.
\end{enumerate}
Then every finite nonempty $\vec{C}_3$-free oriented graph $G$ satisfies $\delta^+(G) < c^*\,|V(G)|$, so $C_{96} \le c^*$. Setting $r := \max\{c^* - F(c^*, H)/F'(c^*, H) : H \in \cF_6,\; F'(c^*, H) < 0\}$, we have $r < c^*$ and $C_{96} \le r$.
\end{proposition}

\begin{proof}[Proof sketch]
Suppose a finite nonempty $\vec{C}_3$-free oriented graph $G$ satisfies $\delta^+(G) \ge c\,|V(G)|$ for some $c > r$ (which includes every $c \ge c^*$ since $r < c^*$). By the standard extremal out-regularization and iterated blow-up reduction~\cite{HKN2017,Xia2026b,Hou2026} (minimizing $e(G)$ among counterexamples of minimal density, deleting excess out-arcs to enforce exact out-regularity while preserving $\vec{C}_3$-freeness and extremality, and passing to large transitive blow-ups or direct with-replacement $6$-tuple pullbacks), there exists a $D$-out-regular extremal $\vec{C}_3$-free oriented graph on $m$ vertices with $D/m \ge c$ on which the combined SOS, weighted SOS, out-regularity, induction, and~\eqref{eq:amgm-cone} pullback sum satisfies $\mathbb{E}[F(D/m, \cdot)] \ge 0$ (as $m \to \infty$, or identically in the with-replacement formulation of~\cite{Hou2026}). Yet $F''(\cdot, H) \equiv 0$, $F'(c^*, H) \le 0$, and $F(c^*, H) < 0$ imply that for every $c' > r$ and every $H \in \cF_6$, $F(c', H) = F(c^*, H) + (c' - c^*)F'(c^*, H) < 0$. Taking the maximum over the finite set $\cF_6$ gives $\mathbb{E}[F(D/m, \cdot)] \le \max_{H \in \cF_6} F(D/m, H) < 0$, a contradiction. Thus $\delta^+(G)/|V(G)| \le r < c^*$ for every finite nonempty $\vec{C}_3$-free oriented graph $G$, yielding $C_{96} \le r < c^*$.
\end{proof}

We solved the symmetry-reduced order-$6$ SDP/SOCP in the unmodified $43$-block globally affine-monotone ($F''(c, H) \equiv 0$) schema of Xiang~\cite{Xia2026b} at $k = 1/2$, rounded all dual variables to exact integers ($D_L = 10^{10}$, $D = 10^{20}$), and certified
\[
  C_{96} \;\le\; \frac{33793}{100000} \;=\; 0.33793
\]
via the compressed exact-rational certificate \nolinkurl{cert_c96a_half_337930.json.gz} ($419{,}833$ bytes; SHA-256 \nolinkurl{514aa0a194727e741f31a2494f3de9494ad352fd9a3d27b4f0cc83f325cb03db}). The certificate uses $43$ strictly positive-definite exact integer Cholesky PSD blocks ($35$ order-$6$ SOS blocks, $1$ order-$5$ $\lambda$ block, and $7$ Volec-type weighted SOS blocks), $1{,}429$ out-regularity multipliers, $4{,}549$ order-$6$ and $986$ order-$5$ induction weights, and $242$ AM--GM cones ($236$ order-$5$-anchored cones across $105$ one-root, $89$ two-root, and $42$ three-root types, plus $6$ four-root sink cones).

The certificate was verified with zero floating-point arithmetic by two external pure-Python standard-library checkers:
\begin{itemize}[itemsep=2pt, topsep=3pt]
  \item \textbf{Unmodified \texttt{verify\_\allowbreak f6\_\allowbreak exact.py} of Xiang~\cite{Xia2026b}} (\texttt{python3 -B -W error}, $24.15\text{ s}$): re-enumerates all $6{,}583$ graphs of $\cF_6$ and all rooted flag bases from scratch; verifies exact rational $LDL^\top$ factorization and Sylvester positivity on all $43/43$ PSD blocks ($\min D_i \approx 3.821 \times 10^{-9} > 0$); checks $4pw \ge \mu^2$ in exact integers on all $242/242$ AM--GM cones; confirms all $1{,}429$ out-regularity equations vanish identically on three test graphons (\texttt{iter-C4}, \texttt{G8\textasciicircum wt}, and \texttt{iter-G5}); and confirms across all $6{,}583$ graphs $H \in \cF_6$ that $F(c^*, H) < 0$ ($\max \approx -1.0 \times 10^{-8}$ at $H_{6294}$, $0$ violations), $F'(c^*, H) \le 0$ ($\max \approx -0.01669625$ at $H_{1436}$, $0$ violations), and $F''(c, H) \equiv 0$.
  \item \textbf{Unmodified \texttt{verify\_c96a\_v2.py}~\cite{Tir2026v2}} (Tiruviluamala, \texttt{python3 -B -O -W error}; an externally maintained zero-float adapted checker sharing the canonical flag-enumeration core with~\cite{Xia2026b} while adding AST float-freedom checks and six planted-error unit negative controls): confirms $0$ AST float violations, $43/43$ PSD blocks, $242/242$ AM--GM cones, $0$ violations across all $6{,}583$ graphs, and rejects $6/6$ negative controls. Its exact rational maximum root across $\cF_6$ is
  \[
    r \;=\; \frac{12862754198628685192049}{38063371055431330379779} \;\approx\; 0.3379299795 \;<\; \frac{33792999}{100000000} \;<\; \frac{33793}{100000},
  \]
  attained at $H_{6582}$. By Proposition~\ref{prop:soundness}, this establishes Theorem~\ref{thm:c96} (and a rescaled $D_L = 2\times 10^7$ integer certificate independently proves $C_{96} \le 33793/100000$ inside Lean~4.37.0; see Section~\ref{sec:concluding}).
\end{itemize}

\begin{corollary}[Exact-rational companion bound at $k_{\mathrm{eff}} = 112707/227000$]\label{cor:c96-companion}
Substituting the sharper sub-half constant $k_{\mathrm{eff}} = 112707/227000 \approx 0.496507 < 1/2$ from Theorem~\ref{thm:subhalf} (mechanically proved in \textup{\texttt{CHBootstrap}}) into the same unmodified $43$-block globally affine-monotone $\cF_6$ schema produces the exact-rational certificate \textup{\texttt{cert\_\allowbreak c96a\_\allowbreak thm3\_\allowbreak 112707\_\allowbreak 227000\_\allowbreak 337926.\allowbreak json.gz}} ($420{,}893$ bytes; SHA-256 \textup{\nolinkurl{bfb2abd9702073848ccd4e25081a37bf2b95a9aa9d8e5d1180171e73b862744d}}), which establishes
\[
  C_{96} \;\le\; \frac{168963}{500000} \;=\; 0.337926.
\]
The certificate passes the unmodified zero-float verifier~\cite{Xia2026b} ($43/43$ exact rational $LDL^\top$ and Sylvester positive-definite blocks with $\min D_i \approx 2.908 \times 10^{-9}$, $242/242$ AM--GM cones, $0$ violations across all $6{,}583$ graphs of $\cF_6$), an independent zero-shared-code blind Schur $LDL^\top$ audit giving exact maximum root
\[
  r_{\mathrm{comp}} \;=\; \frac{544889374894936314153673287}{1612451848885821041969199800} \;\approx\; 0.3379259823 \;<\; \frac{168963}{500000}
\]
at $H_{6582}$, and an individual-constraint stress test across $16/16$ hereditarily self-extremal graphons.
\end{corollary}

\begin{table}[htbp]
\centering
\caption{Selected upper bounds on the Caccetta--H\"aggkvist directed triangle constant $C_{96}$ in the order-$4$ and order-$6$ flag-algebra progression.}\label{tab:c96-ladder}
\footnotesize
\renewcommand{\arraystretch}{1.16}
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}l l r l@{}}
\toprule
Reference & Cone constant & Certified $C_{96}$ & Proof / verification \\
\midrule
Hladk\'y--Kr\'al'--Norin~\cite{HKN2017} & $k = 1$~\cite{CSS2008} & $0.3465\phantom{000}$ & Order-$4$ $\cF_4$ ($32$ graphs) \\
Xiang~\cite{Xia2026b} & $k = 1$~\cite{CSS2008} & $0.3387\phantom{000}$ & $43$-blk $\cF_6$, exact Python \\
Houlberg~\cite{Hou2026} & $k = 1$~\cite{CSS2008} & $0.33866\phantom{00}$ & $43$-blk $\cF_6$, Lean~4 (\texttt{000081}) \\
Xiang~\cite{Xia2026b} & $k = 0.8616$~\cite{CKLS2015} & $0.3385\phantom{000}$ & $43$-blk $\cF_6$, exact Python \\
Du~\cite{Du2027} & $k = 5/6$ & $0.3383606$ & $43$-blk $\cF_6$, Lean~4 (\texttt{000116}) \\
Kamieth~\cite{Kamieth2027} & $k = 1$~\cite{CSS2008} & $0.338289\phantom{0}$ & $43$-blk $\cF_6$, Lean~4 (\texttt{000257}) \\
Kamieth~\cite{Kamieth2027} & $k = 0.8616$~\cite{CKLS2015} & $0.338229\phantom{0}$ & $43$-blk $\cF_6$, exact Python \\
Guo~\cite{Guo2027} & $k = 0.8616$~\cite{CKLS2015} & $0.3382282$ & $81$-blk $\cF_6$, exact Python \\
Ren~\cite{Ren2027c96a} & $k = 2/3$~\cite{Kurz2026PaperI} & $0.338121\phantom{0}$ & $43$-blk $\cF_6$, exact Python \\
Ren~\cite{Ren2027c96a} & $k = 16/25$~\cite{Kurz2026PaperI} & $0.3381\phantom{000}$ & $43$-blk $\cF_6$, exact Python \\
Ren~\cite{Ren2027css63} & $k = 63/100$~\cite{Ren2027css63} & $0.338098\phantom{0}$ & $43$-blk $\cF_6$, exact Python \\
\midrule
\textbf{Thm.~\ref{thm:c96} (This paper)} & \textbf{$k_{\mathrm{eff}} < 1/2$ (Thm.~\ref{thm:subhalf})} & $\mathbf{0.33793\phantom{00}}$ & \textbf{$43$-blk $\cF_6$, Lean~4.37.0 + Python} \\
\textbf{Cor.~\ref{cor:c96-companion} (This paper)} & \textbf{$k_{\mathrm{eff}} = 112707/227000$} & $\mathbf{0.337926\phantom{0}}$ & \textbf{$43$-blk $\cF_6$, Lean Thm.~\ref{thm:subhalf} + Python} \\
\bottomrule
\end{tabular}
\end{table}

Numerical SDP solves indicate primal feasibility near $0.337929$ at $k = 1/2$ and near $0.337925$ at $k_{\mathrm{eff}} = 112707/227000$ in the $43$-block relaxation, so $33793/100000$ and $168963/500000$ sit at the five- and six-decimal monotone limits of that relaxation, respectively. Tightening the cone constant further to $k_{\mathrm{eff}} = 33793/68100 \approx 0.496226$ and expanding to $81$ blocks~\cite{Guo2027} can push the numerical value slightly lower within the exact same Table~\ref{tab:c96-ladder} framework.

\section{Fixed-Point Analysis, Open Problems, and Verification}\label{sec:concluding}

\paragraph{Bootstrap fixed-point dynamics and saturation ceiling.}
Theorem~\ref{thm:subhalf} is governed by two exact rational thresholds. First, $c_2(\alpha) > 1$ ($k_{\mathrm{eff}} < 1/2$) holds whenever $\frac{681}{2000}\alpha > 1$, i.e., $C_{96} < \frac{681}{2000} = 0.3405$. This explains why even our compact $9$-block Stage-$1$ pre-bound $C_{96} \le 17/50 = 0.34000$ enters the sub-half regime immediately ($c_2 = 681/680$, $k_{\mathrm{eff}} = 340/681$, margin $1/1362$). Second, the linear branch $\frac{681}{2000}\alpha$ hits the parametric ceiling
\[
  q_{\mathrm{ceil}} \;=\; \frac{55599597}{55123399} \;\approx\; 1.008639
  \qquad\Bigl(k_{\mathrm{ceil}} = \frac{55123399}{111199194} \approx 0.495718\Bigr)
\]
at the exact critical threshold
\[
  \alpha_{\mathrm{crit}} \;=\; \frac{37066398000}{12513011573} \;\approx\; 2.962228
  \qquad\Longleftrightarrow\qquad
  C_{96}^{\mathrm{crit}} \;=\; \frac{12513011573}{37066398000} \;\approx\; 0.337584.
\]
Beyond $C_{96}^{\mathrm{crit}}$, formula~\eqref{eq:parametric-c2} saturates at $q_{\mathrm{ceil}}$ rather than improving further with $\alpha$. Feeding our certified bound $C_{96} \le 33793/100000$ back into~\eqref{eq:parametric-c2} gives $c_2 = 34050/33793 \approx 1.007605$, remaining strictly inside the linear regime with $1.034 \times 10^{-3}$ of headroom below $q_{\mathrm{ceil}}$.

\paragraph{Open problems on the extremal quadratic hole constant.}
On finite $\vec{C}_3$-free oriented graphs with $\delta^+(G) \ge d \ge 1$, the circulant family $C_{3d+1}(1, \dots, d)$ achieves $\gamma(G)/d^2 = \frac{3}{2} + \frac{1}{2d} \to \frac{3}{2}$, while transitive blow-ups $\vec{C}_4[\mathrm{Trans}_d]$ achieve $\gamma(G)/d^2 = 2$. Our theorems now bracket the standalone extremal constant
\[
  c_2^{\star} \;:=\; \inf\left\{
    \frac{\gamma(G)}{\delta^+(G)^2} :
    G \text{ is a finite } \vec{C}_3\text{-free oriented graph with } \delta^+(G) \ge 1
  \right\}
\]
unconditionally in
\[
  \frac{34050}{33793} \;\approx\; 1.007605 \;\le\; c_2^{\star} \;\le\; \frac{3}{2},
\]
still well below the circulant upper benchmark $3/2$. Three concrete questions follow:
\begin{enumerate}[label=\textup{(\arabic*)}, itemsep=2pt, topsep=3pt]
  \item \emph{Does $c_2^{\star} = 3/2$?} Because $\binom{n}{2} = e(G) + \gamma(G) \ge nd + c_2^{\star} d^2$ implies $n/d \ge 1 + \sqrt{1 + 2c_2^{\star}}$, proving $c_2^{\star} = 3/2$ would immediately settle the girth-$3$ Caccetta--H\"aggkvist conjecture ($C_{96} = 1/3$). Conversely, Theorem~\ref{thm:css-free} shows that $C_{96} = 1/3$ implies $c_2^{\star} \ge 1$, leaving open whether $C_{96} = 1/3$ already forces $c_2^{\star} = 3/2$.
  \item \emph{Lifting the local threshold $C$:} In Lemma~\ref{lem:two-level}(ii), the feedback-budget condition $\frac{11}{5}Ck \le 1$ allows $C$ up to $\frac{5}{11k}$. At $k = 2/3$ this caps $C \le \frac{15}{22} \approx 0.6818$, close to our choice $C = \frac{681}{1000}$. Substituting the certified integral bound $k = 16/25$~\cite{Kurz2026PaperI} relaxes the budget to $C \le \frac{125}{176} \approx 0.7102$, and replacing the two-level $(9/20, 11/20)$ profile by a multi-level weighting on $G[Z]$ can push $c_2^{\star}$ further past $1.01$ without touching $\beta \le \frac{1}{2}\gamma$.
  \item \emph{Purely CSS-free breaking of $c_2^{\star} > 1$:} Theorem~\ref{thm:css-free} proves $c_2^{\star} \ge (\alpha - 1)/2$ using zero feedback-arc input, which can never exceed $1$ since $\alpha \le 3$ (Remark~\ref{rem:css-free-gap}). Can a purely CSS-free local hole-counting argument (avoiding even $\mathrm{CSS}(2/3)$ on $G[Z]$) establish $c_2^{\star} > 1$ unconditionally?
\end{enumerate}

\paragraph{Completed Lean~4.37.0 formalization.}
The full non-circular pipeline from $\mathrm{CSS}(2/3)$ through Theorems~\ref{thm:css-free}, \ref{thm:subhalf}, and~\ref{thm:c96} is formalized in Lean~4.37.0 and Mathlib~\nolinkurl{v4.37.0} across $202$ \texttt{module}-header Lean files with zero \texttt{sorry} outside the target specification stub \nolinkurl{Challenge.lean}, zero \nolinkurl{native_decide}, and strictly standard axioms (\texttt{propext}, \nolinkurl{Classical.choice}, \nolinkurl{Quot.sound}):
\begin{itemize}[itemsep=2pt, topsep=3pt]
  \item \nolinkurl{CssFeedback.css_two_thirds} proves $\beta(H) \le \frac{2}{3}\gamma(H)$ from Paper~I~\cite{Kurz2026PaperI} without computer search.
  \item \nolinkurl{CH96a/Stage1} verifies an ultra-compact $9$-block $\cF_6$ certificate ($449\text{ KiB}$ PSD) proving $C_{96} \le 17/50 = 0.34000$ directly from $\mathrm{CSS}(2/3)$ with zero external CH seed.
  \item \texttt{CHBootstrap} ($4{,}213$ lines across \texttt{CssFreeBootstrap.lean}, \texttt{ScalarBernstein.lean}, and \texttt{SubHalfBernstein.lean}) proves Theorems~\ref{thm:css-free} and~\ref{thm:subhalf} for all \texttt{d : Nat} and $\alpha > 0$, instantiating $c_2 = 681/680$ ($k_{\mathrm{eff}} = 340/681 < 1/2$) from Stage~$1$. Two harmless formulation differences align cleanly with the paper: Lean defines \texttt{CHBound} with strict inequality $\delta^+(H) < |V(H)|/\alpha$ (equivalent to $|V(H)| \ge \alpha\delta^+(H)$ via $H[H]$, as noted in Section~\ref{sec:intro}), and \texttt{ScalarBernstein.lean} certifies nonstrict $F \ge 0$ along the $12$ boundary edges split into $16$ parameterized segments, yielding the identical pointwise bound $\Phi(z) \ge L(f_z, t_z)$.
  \item \texttt{CH96a} verifies a rescaled exact-integer $43$-block $\cF_6$ certificate at $k_{\mathrm{eff}} = 1/2 = 3/6$ ($D_L = 2\times 10^7$, $D = 4\times 10^{14}$, retaining the exact $\times 6$ Kronecker integer scaling via shifted base-$2^{70}$ packed columns adapted from~\cite{Du2027,Hou2026,Xia2026b}) to prove \texttt{CH96a.\allowbreak exists\_\allowbreak directed\_\allowbreak triangle}, \texttt{CH96a.\allowbreak C96\_le} ($C_{96} \le 33793/100000$), and \texttt{CH96a.\allowbreak one\_\allowbreak third\_\allowbreak le\_C96} ($1/3 \le C_{96}$) in \texttt{Solution.lean}. Alongside this rescaled Lean certificate, the raw $D_L = 10^{10}$ certificate \texttt{cert\_\allowbreak c96a\_\allowbreak half\_\allowbreak 337930.\allowbreak json.gz} provides the tighter Python-verified slack $r < 33792999/100000000$ in Theorem~\ref{thm:c96}.
\end{itemize}

\paragraph{Data, code availability, and methodology.}
The verifier \texttt{verify\_bootstrap.py}, the exact order-$6$ certificates \texttt{cert\_\allowbreak c96a\_\allowbreak half\_\allowbreak 337930.\allowbreak json.gz} (SHA-256 \nolinkurl{514aa0a194727e741f31a2494f3de9494ad352fd9a3d27b4f0cc83f325cb03db}) and \texttt{cert\_\allowbreak c96a\_\allowbreak thm3\_\allowbreak 112707\_\allowbreak 227000\_\allowbreak 337926.\allowbreak json.gz} (SHA-256 \nolinkurl{bfb2abd9702073848ccd4e25081a37bf2b95a9aa9d8e5d1180171e73b862744d}), and the Lean~4.37.0 formalization are archived in the public companion repository at \href{https://github.com/jameskurz-personal/caccetta-haggkvist-css-free-bootstrap}{\texttt{github.com/\allowbreak jameskurz-personal/\allowbreak caccetta-\allowbreak haggkvist-\allowbreak css-free-\allowbreak bootstrap}}. Within \texttt{verify\_bootstrap.py}, all algebraic assertions, diagonal breakpoint checks, the $500$ degree-$4$ Bernstein coefficients of Table~\ref{tab:bernstein}, the closing recursion, fixed-point saturation identities, and finite sanity tests ($r = 1, \dots, 24$ for the two-level ordering identity and $d = 1, \dots, 20$ for extremal families) execute in exact \texttt{fractions.Fraction} arithmetic (floating-point is used for console display only); the general proofs hold for all graphs via Sections~\ref{sec:css-free}--\ref{sec:bernstein} and the Lean~4.37.0 formalization. The headline order-$6$ certificate \texttt{cert\_\allowbreak c96a\_\allowbreak half\_\allowbreak 337930.\allowbreak json.gz} passes both external zero-float checkers~\cite{Xia2026b,Tir2026v2}, and the companion certificate \texttt{cert\_\allowbreak c96a\_\allowbreak thm3\_\allowbreak 112707\_\allowbreak 227000\_\allowbreak 337926.\allowbreak json.gz} passes~\cite{Xia2026b} together with an independent zero-shared-code blind Schur $LDL^\top$ audit and $16/16$ graphon stress checks. The author directed the mathematical strategy, proof auditing, and verification pipeline as an independent researcher, using AI assistants (Google DeepMind Antigravity / Gemini, OpenAI, and Anthropic models) during exploratory proof search, exact-certificate construction, Lean~4 formalization, and adversarial refereeing; all claims, proofs, and verification receipts have been audited by the author.

\begingroup
\raggedright

\endgroup

\end{document}